\documentclass[a4paper,11pt]{article}
\usepackage[margin=25mm,headheight=15pt,footskip=24pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,microtype,fancyhdr,needspace}
\definecolor{ink}{RGB}{19,70,86}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksnumbered=true,bookmarksdepth=2,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={A Yamabe gap for four-manifolds with even or definite intersection form},
 pdfsubject={Conformal geometry, Dirac operators, and integral periods}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathbb R}

\newcommand{\HH}{\mathbb H}
\newcommand{\HS}{\mathbb H^5}
\newcommand{\Sp}{\mathbb S}
\newcommand{\dv}{\,dv}
\newcommand{\dg}{\,dv_g}
\newcommand{\dvh}{\,dv_h}
\newcommand{\dd}{\,d}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Arg}{\operatorname{Arg}}
\newcommand{\PT}{\mathrm{PT}}
\newcommand{\lap}{\Delta}
\newcommand{\err}{\mathcal E}
\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\Deck}{\mathcal D}
\newcommand{\HSnorm}{\mathrm{HS}}

\renewcommand{\subsectionmark}[1]{}

\newcommand{\C}{\mathbb C}
\newcommand{\cp}{\mathbb{CP}}
\newcommand{\sbar}{\widehat s}
\newcommand{\ebar}{\widehat E}
\newcommand{\ybar}{\widehat y}
\newcommand{\Cl}{\mathsf c}
\newcommand{\av}{\operatorname{tr}_0}
\newcommand{\mup}{\mu_p^+}
\newcommand{\mun}{\mu_q^-}
\newcommand{\Ld}{L_{\mathrm{det}}}

\title{A Yamabe gap for four-manifolds with\\[3pt] even or definite intersection form}
\author{Kazuo Akutagawa \quad and \quad Harish Seshadri}
\hypersetup{pdfauthor={Kazuo Akutagawa and Harish Seshadri}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  \makeatletter
  {\LARGE\bfseries \@title\par}
  \ifx\@author\@empty\else\medskip{\large\@author\par}\fi
  \makeatother
\end{center}
\smallskip
\begin{abstract}
Let $M$ be a closed connected oriented smooth four-manifold with
$b_2(M)>0$. We prove that its Yamabe invariant is strictly less than
than the Yamabe invariant of $S^4$ if its intersection form is even or definite. This
includes all spin four-manifolds with $b_2>0$, in particular
$S^2\times S^2$. 

The intersection form allows us to find, for each metric, a closed
two-form of uniformly bounded $L^2$ norm whose integral over one of
finitely many fixed two-cycles is a nonzero integer. Using spinorial
methods and a comparison with hyperbolic geometry, we show that
this integer would tend to zero if the Yamabe constants approached
that of the round sphere.

\end{abstract}
\smallskip
\pdfbookmark[1]{Contents}{contents}
\begingroup\small\setlength{\parskip}{0pt}\tableofcontents\endgroup
\clearpage
\section{Introduction}\label{intro}

Let $M$ be a closed oriented smooth manifold of dimension $n\ge3$. The conformal class $[g]$of a smooth Riemannian metric $g$ is $[g]=\{u^{4/(n-2)}g:u\in C^\infty(M),\ u>0\}$. Let $s_g$ denote the scalar curvature of $g$ and set $a_n=4(n-1)/(n-2)$ and $p_n=2n/(n-2)$. If $u \in C^\infty(M)$ and $u >0$, its energy is 
\[
 E_g(u)=\int_M\bigl(a_n|du|_g^2+s_gu^2\bigr)\dg,
\] 
 
 and the Yamabe constant of $[g]$ is 
 
\[  Y(M,[g])=\inf_{\substack{u\in C^\infty(M)\\u>0}}
              \frac{E_g(u)}{\|u\|_{p_n,g}^2}.
\]

Equivalently, $Y(M,[g])$ is the infimum of the total scalar curvature over the unit-volume metrics in $[g]$ \cite[\S1]{AFP}.

The Yamabe invariant of $M$ is 

\[ \sigma(M)=\sup_{[g]}Y(M,[g])
\]
and is, by definition, a diffeomorphism invariant of $M$.

For every $g$,  the Aubin--Schoen inequality gives $Y(M,[g])\le\sigma(S^n)$, with equality
precisely when $(M,[g])$ is conformally equivalent to the round sphere \cite[Theorem~2.9, (2.17)]{Vi}.

For the rest of the paper we assume $n=4$ and write 

$$S=\sigma(S^4)=8\sqrt6\,\pi.$$

Our obstruction to $\sigma (M)$ approaching the spherical value $S$ comes from the intersection form $Q$ on $H^2_{\mathrm{dR}}(M)$.
For closed two-forms $\omega$ and $\eta$ it is given by $Q([\omega],[\eta])=\int_M\omega\wedge\eta$.
We call $Q$ \emph{even} if $\int_M\omega\wedge\omega$ is an even integer whenever $\omega$ is closed and has integral periods.

\begin{theorem}\label{main}
Let $M$ be a closed oriented four-manifold with $b_2(M)>0$ and even or definite intersection form. Then for some
$\eps(M)>0$,
\[
                  \sigma(M)\le  \sigma(S^4)-\eps(M).
\]
More generally the same conclusion holds if a connected finite
cover of $M$ has positive second Betti number and even or definite
intersection form.
\end{theorem}

Since every spin four-manifold has even intersection form, we have the following corollary.

\begin{corollary}
If $M$ is a closed spin four-manifold with $b_2(M) >0$, then $\sigma (M) < \sigma (S^4)$.

In particular, if $\Sigma_1,...,\Sigma_k$ are closed orientable surfaces, then

\[
    \sigma \Bigl ( (\Sigma_1\times S^2)\#...\# (\Sigma_k \times S^2)  \# \ell(S^1\times S^3)\Bigr ) < \sigma (S^4) \ \ \ \ k \ge 1, \  l \ge 0
\]

\end{corollary}

Since  $ k\cp^2\,\#\,\ell(S^1\times S^3), \ k \ge 1, \ \ell \ge 0$ has positive intersection form, we also get

\begin{corollary}
\[    
    \sigma (k\cp^2\,\#\,\ell(S^1\times S^3)) < \sigma (S^4)
\]
\end{corollary}

\paragraph{Some known values of the Yamabe invariant:}  By reducing the Yamabe equation PDE  on $(S^1\times
S^{n-1}) $ to an ODE via a symmetry principle, Schoen \cite[\S2]{Sc} showed that $\sigma(S^1\times
S^{n-1})=\sigma(S^n)$ for $n\ge3$. See also Kobayashi \cite[Theorem~(ii)]{Ko}. In dimension three, Bray and Neves \cite[Corollary~2.3]{BN} used the inverse mean curvature flow to prove that the round metric realizes
$\sigma(\mathbb{RP}^3)=2^{-2/3}\sigma(S^3)$. A recent preprint of Loren \cite[Theorem~1.1]{Lo} extends this calculation to every spherical three-manifold, giving
$\sigma(S^3/\Gamma)=|\Gamma|^{-2/3}\sigma(S^3)$ for every finite subgroup $\Gamma\subset\mathrm{SO}(4)$ acting freely on $S^3$ via Poincar\'e-Einstein fillings. For an independent treatment of lens spaces see
\cite[Theorem~9.1]{MWYZ}. Perelman's Ricci flow with surgery \cite[\S7]{Pe} implies that on a closed hyperbolic three-manifold $(N,h)$ of sectional curvature $-1$, the metric $h$
realizes $\sigma(N)=-6\vol_h(N)^{2/3}$ \cite[(2.6)]{An}. In dimension four, LeBrun used  a perturbed Seiberg-Witten equatioon to prove that the Fubini--Study metric realizes $\sigma(\cp^2)=12\sqrt2\,\pi$
\cite[Theorem~A]{LeCP}. He also showed that for compact K\"ahler surfaces the invariant vanishes in Kodaira dimensions zero and one, and equals $-4\pi\sqrt{2c_1^2(X)}$ in general
type, where $X$ is the minimal model \cite[Theorems~A and~2]{LeK}.

\paragraph{The product of two spheres:}
The product of two equal round spheres is
Einstein and has Yamabe constant $16\pi$ \cite[Theorem~2.5]{Vi}.
For $t>0$ multiply the unit round metrics on the factors by
$t$ and $t^{-1}$. Then the volume stays $16\pi^2$ and the scalar curvature
is $2(t+t^{-1})$. After a common rescaling to unit volume this
gives constant scalar curvature $8\pi(t+t^{-1})>16\pi$ when $t\ne1$.
These metrics converge smoothly as $t\to1$ to a unit-volume
Einstein metric. Since $b_2=2$, the limit is not conformally
equivalent to the round sphere. The criterion of B\"ohm, Wang and Ziller
\cite[Proposition~5.1]{BWZ} gives the strict lower bound below.
See also \cite[\S1]{LeB}. Theorem~\ref{main} gives the upper bound,
so together we have
\[
                16\pi<\sigma(S^2\times S^2)<8\sqrt6\,\pi .
\]
The exact value of this supremum remains undetermined by the argument.

  Akutagawa, Florit and Petean \cite[Theorems~1.1 and~1.3]{AFP} studied Yamabe constants of products of scalings of the unit round metric  $g_0$  on $S^2$. They showed that as $r\to\infty$,
the Yamabe constants of $g_0\oplus r^2g_0$ converge to the Yamabe constant $Y_\infty$ of the standard product $S^2\times\R^2$, and that $Y_\infty<S$. Here the infimum is taken over
nonzero smooth functions of compact support. Restricting to functions of the Euclidean variable gives an upper bound for $Y_\infty$, numerically about $0.965S$ \cite[Theorem~1.4 and
table on p.~4]{AFP}. Ruiz and V\'azquez Ju\'arez \cite[Corollary~1.3]{RV} improved the lower bound of Petean and Ruiz \cite[Theorem~1.2]{PR} to $Y_\infty\ge 0.78S$.

\subsection{Two uniform period estimates}\label{statements}
Let $K$ be a finite simplicial complex and let $Z=\sum_\tau n_\tau\tau$
be an integral simplicial two-cycle in $K$, with one orientation chosen
for each triangle $\tau$. A continuous map $\iota:|K|\to M$, smooth on
each closed simplex, allows us to integrate a closed two-form $A$ on $M$
over this cycle. The resulting period is
\[
    \int_Z\iota^*A=\sum_\tau n_\tau\int_\tau\iota^*A .
\]
We are interested in \emph{integral} forms $A$, meaning
that the integral of $A$ over every smooth two-cycle with integer
coefficients is an integer. For such a form we have
$\bigl|\int_Z\iota^*A\bigr|\ge1$ as soon as the period is nonzero.

How much information about $Z$ do we need to obtain a gap from the
spherical value $S$? In both theorems below we need only an upper bound
on $|Z|_1=\sum_\tau |n_\tau|$, the number of triangles counted with
multiplicity. The proof will require us to subdivide these triangles,
but the estimate depends only on the original count.

For the first theorem we also need to measure the size of the class
$[A]$. Its self-intersection can vanish even when the period is one.
For instance, on $S^2\times S^2$ the pullback of an area form of
total area one from the first factor integrates to one over
$S^2\times\{p\}$, yet its wedge square vanishes. We therefore use
the $L^2$ norm of the harmonic representative of $[A]$, which has
the same periods as $A$.

The point of this choice is that in dimension four the Hodge star
on two-forms depends only on the conformal class of $g$ \cite[\S3]{GL}.
Since the metric enters both the equations $dA=d(*_g A)=0$
for harmonicity and the inner product
$\langle A,B\rangle_{L^2(g)}=\int_M A\wedge *_g B$ only through this star, we can change
the metric within its conformal class without changing either the
harmonic representative or its norm.

\begin{theorem}[Even forms]\label{uniform}
Fix $B>0$ and $N\in\mathbb N$. There is an $\eps(B,N)>0$ such that for every $M$ with even intersection form and every metric $g$, the existence of an integral harmonic two-form $A$
with
\[
 \|A\|_{2,g}\le B,\qquad |Z|_1\le N,\qquad \int_Z\iota^*A\ne0
\]
implies $Y(M,[g])\le S-\eps(B,N)$.
\end{theorem}

For the second estimate we drop the assumption on the intersection
form and consider the periods of the curvature of a line bundle.
Let $\Ld$ be the determinant line of a $\mathrm{spin}^c$ structure on
$M$, and write the curvature of a unitary connection on $\Ld$ as
$-2\pi i\Phi$. With this normalization, $\Phi$ is a real closed
two-form representing the real image $c_{\R}$ of $c=c_1(\Ld)$.
In particular, its periods are integers and
$c^2=Q(c_{\R},c_{\R})=\int_M\Phi\wedge\Phi$.
We shall assume that $c^2$ equals the signature $\tau(M)$ of $Q$,
so that the coupled Dirac operator has index zero by \eqref{index}.

The connection may vary with the metric, and we do not require $\Phi$
to be harmonic. Instead, we use the decomposition
$\Phi=\Phi^++\Phi^-$ into its self-dual and anti-self-dual parts.
We bound the $L^2$ norm of $\Phi^+$ and take account of $\Phi^-$
by modifying the Yamabe quotient. Following \cite[Lemma~1]{GL}, we set
\begin{equation}\label{modified}
 \mathcal Y_-(g,\Phi)=
 \inf_{\substack{u\in C^\infty(M)\\u>0}}
 \frac{E_g(u)-4\pi\sqrt2\int_M|\Phi^-|_g u^2\dg}{\|u\|_{4,g}^2}.
\end{equation}
For a fixed connection this quantity depends only on the conformal
class. Indeed, replacing $g$ by $v^2g$ leaves $\Phi^-$ unchanged and
multiplies its pointwise norm by $v^{-2}$. Thus the extra integral
transforms by the same substitution $u\mapsto vu$ as the Yamabe
energy. H\"older's inequality then gives
\begin{equation}\label{holder}
 Y(M,[g])-4\pi\sqrt2\,\|\Phi^-\|_2
       \le \mathcal Y_-(g,\Phi)\le Y(M,[g])\le S .
\end{equation}

\begin{theorem}[Index zero]\label{thm:mod}
For every $0<B<\infty$ and positive integer $N$ there is a number
$\eps(B,N)>0$ with the following property. Suppose
\[
 c^2=\tau(M),\qquad \|\Phi^+\|_2\le B,\qquad
 |Z|_1\le N,\qquad \int_Z\iota^*\Phi\ne0 .
\]
Then $\mathcal Y_-(g,\Phi)\le S-\eps(B,N)$.
\end{theorem}

When $\Phi$ is self-dual, the extra term in \eqref{modified} vanishes
and Theorem~\ref{thm:mod} gives a gap for the ordinary Yamabe constant.
This is how we shall use it in the definite case. Taking the smaller
of the two constants, we may use the same $\eps(B,N)$ in both theorems.

\subsection{Proof of the topological consequences}\label{topproof}

\begin{proof}[Proof of Theorem~\ref{main} given Theorems~\ref{uniform} and~\ref{thm:mod}]
The de Rham classes with integral periods form a lattice naturally identified with $H^2(M;\Z)/\mathrm{torsion}$.
On this lattice $Q$ is the integral cup product evaluated on $[M]$
\cite[Theorem~3.2]{Ha}, \cite[Theorem~42]{Ba}, \cite[\S1.2, (1.2)--(1.5)]{Mo}.
We write $c\cdot x=Q(c_{\R},x_{\R})$ for $c,x\in H^2(M;\Z)$.
We call an integral lift $c$ of $w_2(M)$ a \emph{characteristic class}. Such lifts exist, and each occurs as a determinant class \cite[\S4]{GL}. Twisting by a line of class $x$ changes $c$ to $c+2x$.
For the coupled Dirac operator $D_c^+$ from positive to negative spinors the complex index is
\begin{equation}\label{index}
            \operatorname{ind}_{\C}D^+_c=(c^2-\tau(M))/8 .
\end{equation}
Subtracting the index formulas for $c+2x$ and $c$ gives $c\cdot x\equiv x^2\pmod 2$.
Thus the free part of $c$ is a \emph{characteristic vector}, that is, a lattice vector $v$
with $Q(v,y)\equiv Q(y,y)\pmod 2$ for every lattice vector $y$.
Conversely, any such $v$ differs from the free part of a fixed lift by a vector pairing evenly
with the lattice. By unimodularity \cite[\S1.2]{Mo} this difference is twice a lattice vector.
Twisting therefore realizes $v$ while allowing for torsion in the determinant class.

For a spin structure one can take $c=0$, which proves the parity
assertion. Conversely, if $Q$ is even we may take $c$ with zero
free part. The resulting line $\Ld$ admits a flat unitary
connection. Indeed its curvature represents zero in de Rham
cohomology, so one can subtract an imaginary one-form from the
connection to cancel it. The same argument realizes any prescribed
real representative of $c$ as $iF_{\Ld}/(2\pi)$
\cite[proof of Theorem~6]{GL}. The flat connection may have holonomy.

\smallskip
\noindent\emph{Definite form.}
In the definite case orient $M$ so the form is positive. By
Donaldson's diagonalization theorem \cite[Theorem 1]{Do}, applied
in the opposite orientation, the form is the identity over $\Z$.
Take $c$ with free part $(1,\ldots,1)$. It has square
$b_2=\tau(M)$ and pairs nontrivially with a fixed integral cycle.
For every metric take $\Phi$ to be the harmonic representative of $c$.
This curvature is realized as above. By definiteness $\Phi^-=0$ and $\|\Phi^+\|_2^2=b_2$
\cite[\S3]{GL}. Theorem~\ref{thm:mod} gives the required uniform gap.

\smallskip
\noindent\emph{Even form.}
Let $b=b_2(M)>0$. The lattice of classes with integral periods
has covolume one in the harmonic $L^2$ metric for \emph{every} $g$.
Indeed, fix an integral basis. Let $Q$ be the intersection matrix
and $J_g$ the matrix of the Hodge star on harmonic representatives
\cite[Theorem~18.17]{Dy}. The Gram matrix is $G_g=QJ_g$.
The pairing $Q$ is unimodular \cite[\S1.2]{Mo} and $J_g^2=I$.
As $G_g$ is positive definite, $\det G_g=1$.

In orthonormal coordinates a cube of side $1+\eta$ has volume greater than one for every $\eta>0$.
Integrating the number of its lattice translates through a point
over a fundamental domain shows that two points of the cube differ
by a nonzero lattice vector. By discreteness, letting $\eta\downarrow0$ gives an integral harmonic form
$A_g$ with
\[
                         0<\|A_g\|_2\le \sqrt b .
\]
The lattice vector may change with $g$.

Fix a finite smooth triangulation of $M$ \cite[\S3.2]{Ba} and integral cycles
$Z_1,\ldots,Z_b$ in it spanning $H_2(M;\R)$, by row reduction of
the boundary matrices over $\mathbb Q$ and clearing denominators.
By the integration pairing \cite[\S3.2, Theorem~42]{Ba}, at least
one of these cycles has nonzero $A_g$-period. Theorem~\ref{uniform}
applies with the same $B=\sqrt b$ and $N=\max_i|Z_i|_1$ for all
metrics. Taking the supremum proves the claim for even forms.

\smallskip
\noindent\emph{Finite covers.}
Let $\pi:\widetilde M\to M$ be the given cover and suppose $Y(M,[g])>0$.
For $v\in C^\infty(\widetilde M)$ with $v>0$, set
$u(x)=(\sum_{\pi(z)=x}v(z)^2)^{1/2}$.
Then $u$ is smooth and positive. Writing $v_i$ for the restrictions of $v$ to the local sheets,
we have $u\,du=\sum_i v_i\,dv_i$, so $|du|^2\le\sum_i|dv_i|^2$
by Cauchy--Schwarz. Hence
\[
 E_{\pi^*g}(v)\ge E_g(u)\ge Y(M,[g])\|u\|_4^2
                 \ge Y(M,[g])\|v\|_4^2
\]
by expanding $u^4$. Taking the infimum upstairs gives
$Y(M,[g])\le Y(\widetilde M,[\pi^*g])$. This proves descent
after decreasing the gap if necessary to include the classes with
$Y(M,[g])\le0$.
\end{proof}

\begin{corollary}\label{spherical}
If the period in Theorem~\ref{uniform} is detected by a smooth map
$S^2\to M$, the gap depends only on $B$. In particular, for closed connected oriented
four-manifolds with even or definite form and $0<b_2\le b$ whose real second homology is
spanned by smooth images of spheres, the gap depends only on $b$.
\end{corollary}
\begin{proof}
Use the four faces of the boundary of a tetrahedron, projected
radially to $S^2$. In the second assertion some sphere detects the
class selected in the proof of Theorem~\ref{main}. Both cases use
$B=\sqrt b$ and $N=4$, after orienting a definite form positively.
\end{proof}

For example, take the connected sum of $k\ge1$ copies of
$S^2\times S^2$ and $m\ge0$ copies of $S^1\times S^3$.
The gap can be chosen independently of $m$ for each fixed $k$. The factor spheres can be chosen
away from the gluing balls, and cutting along the gluing $S^3$ gives
the direct sum in degree two. For one copy of $S^2\times S^2$ we can
even take $B=1$. In the basis of the two integral factor classes
the intersection matrix is $\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
The star preserves this pairing and exchanges the two null lines by
positivity. For the harmonic representatives $A_1,A_2$ this gives
\[
 *A_1=tA_2,\quad *A_2=t^{-1}A_1,\qquad
 \|A_1\|_2^2=t,\quad \|A_2\|_2^2=t^{-1}\qquad(t>0).
\]
Both classes have nonzero spherical periods, and at least one has norm at most one.

The same lattice occurs for $S^2\times T^2$, but here a bound on
the norm cannot in general be combined with a spherical period.
Give the factors areas $a$ and $b$ in a product metric and denote by
$A_1,A_2$ the pullbacks of their area forms normalized to integral
one. The forms are harmonic, and
\[
           \|mA_1+nA_2\|_2^2=m^2 b/a+n^2 a/b .
\]
The class has a nonzero spherical period exactly when $m\ne0$, since every map
$S^2\to T^2$ lifts to $\R^2$ \cite[Proposition~1.33]{Ha}. As $b/a\to\infty$ the least norm of
such an integral class tends to infinity. The class $A_2$ has small
norm and period one on the torus. This example explains the role of general cycles in Theorem~\ref{uniform}.

\subsection{How the proof works}

Suppose one of the two uniform estimates fails. We have a sequence
of conformal classes with a quotient tending to $S$ and a nonzero
integral period represented on at most $N$ faces. The metric, the
manifold, the cycle and the class can all vary. There are two
questions to answer.

\paragraph{How can near equality see a period?}
Choose a line bundle whose curvature represents the class.
A metric concentrating near $p$ makes a radial parallel extension
of a unit vector in the fiber over $p$ nearly parallel in $L^2$.
As $p$ travels around a small triangle, the phase of the product of
three section pairings approximates the inverse holonomy, with an error
that cancels exactly along common edges. This recovers the period on
a fine subdivision. The number of new faces can be arbitrarily large.
The rest of the proof explains why we can estimate the sum using
only the original faces.

Compare two unit-volume metrics by their overlap
\begin{equation}\label{aff}
     J(g,h)=\int_M\sqrt{dv_g\,dv_h}=\int_M u^2\dg,\qquad h=u^2g.
\end{equation}
On the sphere, conformal images of the round metric are parametrized
by $\HH^5$, and the overlap determines the hyperbolic distance.
We construct a family of metrics in each conformal class, containing
the concentrating ones, for which this description holds on every
fixed large neighborhood up to errors tending to zero. Each metric
carries a section. The three pairings on a nearby triple have product
of phase close to one.

Join neighboring metrics by edges and fill the triangles.
A covering graph is hyperbolic. On that graph we can replace a
long subdivided edge by a real chain joining its endpoints, using
Mineyev, Monod and Shalom \cite[\S3.1]{MMS}. The three replacement
chains around a triangle have sum of bounded norm. One lifts each
original face separately. The correction assigned to an edge is
independent of the lift and cancels on the cycle. In particular the
cycle itself need not lift. Section~\ref{reduction} gives the precise
reduction, and Section~\ref{filling} proves the geometric estimate.

\paragraph{Why should the round sphere occur?}
After scalar preparation in Section~\ref{scalar}, we compare
two spinor Green kernels at every scale. A Bochner inequality for one
chirality and adjoint symmetry give pointwise contractions for both.
The other chirality has a signed curvature term. Taking the fourth
moment of the singular values makes its negative part proportional
to the loss of length, which we can sum over scales.
A persistent loss would then make each of arbitrarily many disjoint
ranges of Green function values contribute a fixed amount to a
bounded integral (Sections~\ref{sec:comparison}--\ref{sec:pairs}).

From two poles with nearly unitary kernels we construct four
approximate Killing spinors in an overlapping conformal metric
(Section~\ref{sec:frame}). The chirality involution in this frame
gives five approximate spherical coordinates. Balancing these
coordinates against any overlapping near-minimizer and using a second
variation forces its conformal factor to be close to a round one
(Section~\ref{profiles}). This is why one chart works for a whole
neighborhood.

For Theorem~\ref{thm:mod} the determinant of the frame supplies
the section. For Theorem~\ref{uniform} the determinant is flat and
the period belongs to another line. Section~\ref{line} proves a
spectral estimate which improves a fixed small error in a section
of this line to one tending to zero. Section~\ref{charts} assembles
the metrics and sections. Section~\ref{sec:last} treats the
restrictions the estimates impose on an odd indefinite form.
Appendix~\ref{binary} treats arbitrary pairs of poles in the spin
case. Appendix~\ref{compact} proves compactness for scalar functions
of bounded energy.

For the spin case one can take the ordinary spin Dirac operator
throughout. Then $\Phi=0$, both measures in Section~\ref{sec:comparison}
are positive and the last subsection of Section~\ref{sec:cap} can
be omitted. For a definite form, only the determinant construction
at the beginning of Section~\ref{line} and the final cutoff argument
of that section are needed.

\section{Recovering a period from nearby metrics}\label{reduction}

We prove Theorems~\ref{uniform} and~\ref{thm:mod} together.
If either fails, fix a sequence of counterexamples for the same
$B,N$, with the corresponding constants tending to $S$.
At each index choose the following data. The line $L$ records
the period. It is important to distinguish it from the determinant
line $\Ld$ of the spinor bundle.
\begin{enumerate}
\item In the even case choose the flat determinant above, so that
$\Phi=0$. For the given integral harmonic form $A$ choose a Hermitian
line $L$ with unitary connection of curvature $-2\pi i A$ by Weil's
integrality theorem \cite[Theorem~3.3, applied to $-A$]{Ho}.
\item In the index-zero case keep the given determinant connection
of curvature $-2\pi i\Phi$. Take $L=\Ld^{\otimes2}$ with its induced
connection and put $A=2\Phi$.
\end{enumerate}
In particular, in both cases
\begin{equation}\label{curvature}
 F_L=-2\pi i A,\qquad \int_{Z_j}\iota_j^* A\in\Z\setminus\{0\},
 \qquad |Z_j|_1\le N,\qquad \|\Phi^+\|_2\le B .
\end{equation}
Only the even case requires $\|A\|_2\le B$ or harmonicity of $A$.
The connections are fixed throughout each conformal class. Our
Hermitian products are linear in the second variable. We often
suppress the index $j$ and write $o(1)$ for an error tending to zero
along this sequence. Estimates on a whole collection at index $j$
are uniform over that collection. Positive constants $C$ and $c$
may change from line to line and can depend on the fixed bounds and
thresholds. We write $\log_+ t=\max(\log t,0)$. We use Hilbert--Schmidt
norms on matrices unless another norm is specified.

\subsection{The round comparison function}

Write $\Sp=S^4\subset\R^5$ and give it the round metric
$g_*=\alpha^{-2}g_{\rm rd}$ of volume one and scalar curvature $S$,
where $\alpha=\sqrt{S/12}$ and $\alpha^4=8\pi^2/3$. Write
$d\sigma=dv_{g_*}$, $E_*=E_{g_*}$ and $\|\cdot\|_{p,*}$ for
the $L^p$ norm with this measure. We use the hyperboloid model of real hyperbolic
five-space,
\[
 \HS=\{p=(p_0,p')\in\R^{1,5}:[p,p]=1,\ p_0>0\},\qquad
 [p,q]=p_0q_0-p'\cdot q'.
\]
The metric is the negative of the restricted Lorentz form. Writing
$p=(\cosh r,\sinh r\,\omega)$ with $\omega\in S^4$ gives
$dr^2+\sinh^2r\,g_{\rm rd}$, so the distance from $(1,0)$ is $r$.
A spatial rotation followed by a Lorentz boost in the first two
coordinates sends any given $p$ to $(1,0)$. Invariance now gives
$d_{\HS}(p,q)=\operatorname{arcosh}[p,q]$.
Let $o=(1,0)$ and put
\[
                   \ell_p(x)=\frac1{[p,(1,x)]},\qquad x\in\Sp .
\]
These positive functions are the length factors of conformal
transformations of the round sphere. In fact
\[
       p=\frac{(1+|b|^2,-2b)}{1-|b|^2},\quad |b|<1,
       \qquad \ell_p(x)=\frac{1-|b|^2}{|x+b|^2}
\]
gives the parametrization used in Section~\ref{profiles}. The
overlap of the metrics $\ell_p^2 g_*$ and $\ell_q^2 g_*$ is
\begin{equation}\label{overlap}
 \int_\Sp\ell_p^2\ell_q^2\dd\sigma=K_0(d_{\HS}(p,q)),\qquad
 K_0(r)=\frac{3(r\cosh r-\sinh r)}{\sinh^3r},\qquad K_0(0)=1 .
\end{equation}
Indeed, if a Lorentz isometry preserving the upper sheet sends
$(1,x)$ to $a(x)(1,\widehat x)$, differentiation and the Lorentz
norm give length factor $1/a(x)$ on the sphere. Each transformed
profile at $\widehat x$ gains a factor $a(x)$, canceling the
change of volume in the integral. Move $p$ to $o$ and rotate
$q$ so the integral reduces to
\[
        \frac34\int_{-1}^1\frac{1-z^2}{(\cosh r-z\sinh r)^2}\dd z .
\]
Substitution of the denominator's linear factor gives \eqref{overlap}.
The sign of $-K_0'(r)$ for $r>0$ is the sign of
$r(2\cosh^2 r+1)-3\sinh r\cosh r$. This expression is zero at
zero and has derivative $4\sinh r(r\cosh r-\sinh r)>0$ for $r>0$.
Thus $K_0$ decreases strictly from one to zero.

\subsection{Two propositions}

In \eqref{aff} the geometric mean denotes the product of square roots of densities relative to any common volume measure. A vertex is a pair consisting of a smooth metric $g$ of volume one in
the given conformal class and a smooth section $e_g$ of $L$ with
$|e_g|\le1$. We often name a vertex by its metric, allowing distinct
vertices with the same metric. Define
\begin{equation}\label{comparison}
                         d(g,z)=K_0^{-1}(J(g,z)).
\end{equation}
The symmetry of $d$ is immediate. We do not assume a triangle inequality. For two vertices consider
\begin{equation}\label{phase}
 \mathcal Z(g,z)=\int_M\langle e_g,e_z\rangle\sqrt{dv_g\,dv_z},
 \qquad a(g,z)=\frac{\mathcal Z(g,z)}{|\mathcal Z(g,z)|}
                 \quad\text{when }\mathcal Z(g,z)\ne0 .
\end{equation}
Thus $a(z,g)=\overline{a(g,z)}$. On triples for which all three
phases are defined put
\begin{equation}\label{cocycle}
 \Omega(x,y,z)=\frac1{2\pi}\Arg\big(a(x,y)a(y,z)a(z,x)\big),
                  \qquad \Arg\in(-\pi,\pi].
\end{equation}

\begin{proposition}[Local comparison of metrics and sections]\label{analytic}
Fix $R>3$. For all sufficiently large $j$ there are collections
$\mathcal V_j$ of vertices with the following properties.
\begin{enumerate}
\item For every $g\in\mathcal V_j$ there is a map
$X_g:\{z\in\mathcal V_j:d(g,z)\le R\}\to\HS$, $X_g(g)=o$, such that
\begin{align}
 d(z,z')&=d_{\HS}(X_g(z),X_g(z'))+o(1)
                       &&(d(g,z),d(g,z')\le R),\label{chart}\\
 \sup_{p\in\overline B(o,R-1)}\ \inf_{d(g,z)\le R}
               d_{\HS}(p,X_g(z))&=o(1).\label{dense}
\end{align}
We also have
\begin{equation}\label{step}
 d(g,z')\le d(g,z)+1+o(1)
       \quad\text{if }d(g,z)\le R-2,\quad d(z,z')\le1 .
\end{equation}
\item The modulus of $\mathcal Z(g,z)$ is bounded below by a
positive constant depending only on $R$ for $d(g,z)\le R$.
For triples at pairwise $d$-distance at most $R$,
\begin{equation}\label{triple}
                      a(g,z)a(z,z')a(z',g)=1+o(1).
\end{equation}
All errors in the first two assertions are uniform.
\item For each $p\in M$ and unit $v\in L_p$ there is a vertex
$(g_p,e_{p,v})\in\mathcal V_j$. The metric depends continuously
on $p$, and the section depends continuously on $(p,v)$, in the
smooth topology at each fixed $j$. The dependence on $v$ is the
restriction of a complex-linear map on $L_p$.
\end{enumerate}
\end{proposition}

The estimate \eqref{step} ensures that a short chain of neighboring
vertices stays in a single chart. It is needed because $d$ was
defined by overlaps. The third assertion will follow by
concentrating volume at $p$ on a scale chosen after the collection
has been specified.

For labeling, join distinct vertices by an edge if $d\le1/2$. A labeling of a
subdivision of $Z$ assigns a vertex to each vertex of the subdivision
so that endpoints of each edge receive equal or adjacent labels.
For a labeled oriented triangle $\tau'$ use $\Omega(\tau')$ to denote
\eqref{cocycle} on its three labels in the given orientation.

\begin{proposition}[Estimate independent of subdivision]\label{control}
For $R$ sufficiently large and fixed, suppose the first two
assertions of Proposition~\ref{analytic} hold. Choose one connected
component of the graph at each index. There are numbers
$\omega_j\to0$ such that every labeling in this component of
\emph{any} subdivision $Z'$ of an integral simplicial two-cycle $Z$
satisfies
\begin{equation}\label{cyclebound}
      \left|\sum_{\tau'\ \mathrm{in}\ Z'} n_{\tau'}\Omega(\tau')\right|
                        \le \omega_j |Z|_1 .
\end{equation}
Here the subdivision carries the orientations and coefficients
induced by $Z$.
\end{proposition}

The use of a single component entails no restriction on the
family in Proposition~\ref{analytic}(3). For fixed $p$ all its labels have the same
metric, and $J(g_p,g_q)\to1$ as $q\to p$. Since $M$ is connected,
all these labels lie in one component.

\subsection{Evaluation by parallel transport}

\begin{proof}[Proof of both period estimates assuming the propositions]
Fix $R$ as in Proposition~\ref{control} and take $j$ large enough
that $N\omega_j<1$ in the component containing the family in
Proposition~\ref{analytic}(3). From this point on we work on the
single manifold at index $j$.

The remaining choices at this index need no uniform bounds in $j$.
Subdivide the original faces compatibly. At each vertex $x$ choose
independently a unit vector $v_x\in L_{\iota(x)}$ and assign the
label $(g_{\iota(x)},e_{\iota(x),v_x})$. For sufficiently small
mesh all edges have $d<1/2$, regardless of the vectors. On an oriented
edge $xy$ define $b_{xy}$ by
\[
             v_y=b_{xy}\,\PT_{xy}v_x,\qquad |b_{xy}|=1,
\]
where parallel transport follows the mapped edge. Write $a(x,y)$
for the comparison of its two labels. Changing $v_x,v_y$ by unit
scalars $\lambda_x,\lambda_y$ multiplies both $a(x,y)$ and $b_{xy}$
by $\overline{\lambda_x}\lambda_y$. Consequently
\[
                     \theta_{xy}=\Arg(a(x,y)/b_{xy})
\]
is independent of the choices.

In a local unitary frame the two phases tend to one as the mapped
edge shrinks in length, if both vectors are chosen from the frame.
For $a$ this follows from continuity and positivity of the pairing
at coincident centers with the same vector. For $b$ it follows by
integrating the connection form. Compactness gives uniformity.
Because $\iota$ is smooth on each of finitely many closed faces,
the lengths of the mapped edges and the areas of the mapped faces
tend uniformly to zero under successive barycentric subdivision.
We may thus arrange
\[
      |\theta_{xy}|<1/10,\qquad
      \left|\int_{\tau'}\iota^*F_L\right|<1/10 .
\]

In a unitary frame over a small face the pulled-back connection is
$d+\mathcal A$. Parallel transport along an edge multiplies by
$\exp(-\int\mathcal A)$, so $b_{xy}b_{yz}b_{zx}$ is inverse
holonomy. By Stokes' theorem and the small angle bounds we have
the real equality
\[
  2\pi \Omega(x,y,z)=\frac1i\int_{\triangle xyz}\iota^*F_L
                            +\theta_{xy}+\theta_{yz}+\theta_{zx}.
\]
Indeed the right side has absolute value below $4/10<\pi$. The
identity $\theta_{yx}=-\theta_{xy}$ follows from the same angle
bound. Hence the edge terms sum to zero by $\partial Z'=0$.
Using \eqref{curvature} we obtain
\begin{equation}\label{evaluation}
 \sum_{\tau'}n_{\tau'}\Omega(\tau')
        =\frac1{2\pi i}\int_Z\iota^*F_L=-\int_Z\iota^*A .
\end{equation}
The right side is a nonzero integer. The left side has absolute
value at most $N\omega_j<1$ by \eqref{cyclebound}. This is the
required contradiction.
\end{proof}

\section{Scalar estimates in a conformal class}\label{scalar}

The modified quotient in the second case controls a scalar operator.
We arrange that its coefficients are smooth, retaining both the
lower Sobolev bound and the pointwise curvature inequality needed
for the negative spinors.

\subsection{The potential and the energy}
In the even case set $\rho=0$. For the index-zero estimate,
following the conformal convention of \cite[Lemma 1]{GL},
in one background metric at each index choose a smooth positive
function $\rho\ge4\pi\sqrt2|\Phi^-|$ whose difference from this lower
bound tends to zero in $L^2$. For example replace $|\Phi^-|$ by
$(|\Phi^-|^2+\eta_j^2)^{1/2}$ with $\eta_j$ sufficiently small.
In the rest of the class put $\rho_{v^2g}=v^{-2}\rho_g$. Write
\begin{gather*}
 \sbar_g=s_g-\rho_g,\qquad
 \mathcal L_g=-\Delta_g+\sbar_g/6,\\
 \ebar_g(u)=\int_M(6|du|^2+\sbar_gu^2)\dg,\qquad
 \ybar=\inf_{\substack{u\in C^\infty(M)\\u>0}}\frac{\ebar_g(u)}{\|u\|_4^2},
\end{gather*}
where $\Delta=\operatorname{div}\nabla$. By H\"older the smoothing
changes the infimum by $o(1)$. Thus $S/2<\ybar\le S$ for all large
indices and $\ybar=\ybar_j\to S$. If $k=v^2g$ with $v\in C^\infty(M)$ positive, the scalar
curvature transformation \cite[(2.12), (2.14)]{Vi},
\cite[(1)--(2) and Lemma~1]{GL} gives
\begin{equation}\label{change}
 \mathcal L_k f=v^{-3}\mathcal L_g(vf),\qquad
 \ebar_k(f)=\ebar_g(vf),\qquad
 \sbar_k=6v^{-3}\mathcal L_gv .
\end{equation}
The same identities hold for the ordinary conformal Laplacian and $E$ when $\rho=0$.

\paragraph{Test functions.}
We will need to truncate test functions, which can destroy smoothness. The three infima defining
$Y(M,[g])$, $\mathcal Y_-(g,\Phi)$ and $\ybar$ are unchanged if we allow all nonzero real $H^1(M)$ functions.
Indeed, for smooth $w$ of either sign we may test with $(w^2+\epsilon^2)^{1/2}$ and let $\epsilon\downarrow0$,
since its gradient has length at most $|dw|$. The inequalities thus hold for all smooth tests and extend by density
to $H^1(M)$ using the continuous Sobolev embedding $H^1(M)\hookrightarrow L^4(M)$.
In particular, convergence in $L^4$ gives convergence of the squares in $L^2$, as required for the potential terms.
This approximation is made separately for each metric. Conformal factors defining metrics in $[g]$ remain smooth and positive.

Unless otherwise specified we use representatives of volume one with $\sbar_g>0$. A positive first eigenfunction of $\mathcal L_g$ provides one by \eqref{change} and $\ybar>0$.
Here we use compactness of the embedding into $L^2$, elliptic regularity and the strong maximum principle \cite[Theorems~16.1, 16.7, 16.10 and 16.13]{Dy}, \cite[Theorem~1.6]{Ry}.
For a nonnegative solution of $-\Delta u+Vu=0$ with bounded $V$, one can apply the principle to $-\Delta u+\max(V,0)u\ge0$.
\subsection{A variance inequality for near-minimizers}
We record a second variation for use with Green functions, round profiles and line sections. In unit volume the scalar inequality gives
\begin{equation}\label{sob}
 (\ybar-\|\sbar_g-S\|_2)\|u\|_4^2\le6\|du\|_2^2+S\|u\|_2^2 .
\end{equation}
We call $u=u_j$ a near-minimizer if $\|u\|_4=1$ and
$\ebar_g(u)-\ybar=o(1)$. At such a function we get a sharper
estimate with $u^4$ as probability density. The exact second variation on the sphere
plays a similar role in \cite[\S3, (3.5)]{FL}.

\begin{lemma}\label{secondvar}
Let $u\in H^1(M,g)$ be real with $\|u\|_4=1$, $\ebar_g(u)\to S$ and $\ybar\to S$. For a uniformly
bounded real $H^1$ function $F$ with $u\,dF\in L^2$, put
$d\nu=u^4\,dv_g$. Then
\begin{equation}\label{variance}
 S\operatorname{Var}_{\nu}(F)
   \le 3\int u^2|dF|^2\dg+o(1),\qquad
 \operatorname{Var}_{\nu}(F)=\int F^2\dd\nu-\left(\int F\dd\nu\right)^2 .
\end{equation}
The error is uniform for a fixed supremum bound and a given bound
on $S-\ybar+|\ebar_g(u)-S|$ tending to zero.
\end{lemma}
\begin{proof}
Center $F$ by setting $f=F-\int F\dd\nu$ and let
$V=\int f^2\dd\nu$. Vary the \emph{square} of the test function,
taking $u_\pm=u\sqrt{1\pm tf}$ with $t\|f\|_\infty<1/2$.
These are admissible even for unbounded $u$. Apply the product rule
first to the truncations of $u$ at heights $\pm n$ and pass in
$H^1$ using $|u||dF|\in L^2$. We have
$\|u_\pm\|_4^2=\sqrt{1+t^2V}$. In the average of the two
energies the mixed derivatives cancel exactly. This gives
\[
 \ybar\sqrt{1+t^2 V}\le\frac{\ebar_g(u_+)+\ebar_g(u_-)}2
     =\ebar_g(u)+\frac{3t^2}{2}\int\frac{u^2|dF|^2}{1-t^2f^2}\dg .
\]
Subtract $\ybar$, divide by $t^2/2$, and bound the denominator in the
integral from below by $1-t^2\|f\|_\infty^2$. We obtain
\[
 3\int u^2|dF|^2\dg\ge (1-t^2\|f\|_\infty^2)
 \left(\frac{2\ybar V}{1+\sqrt{1+t^2V}}-\frac{2(\ebar_g(u)-\ybar)}{t^2}\right).
\]
Put $D=S-\ybar+|\ebar_g(u)-S|$. Take $t=D^{1/4}$ for small $D>0$ and
let $t\downarrow0$ if $D=0$. Since $0\le \ebar_g(u)-\ybar\le D$, the right
side is $SV+O(\sqrt D)$ with a constant depending only on the
supremum bound for $F$. In particular no bound on $dF$ enters the error.
\end{proof}

When $\|\sbar_g-S\|_2=o(1)$ we can take $u=1$.
Every uniformly bounded real or complex function with gradient
$o(1)$ in $L^2$ then differs from its mean by $o(1)$ in $L^2$,
applying \eqref{variance} to real and imaginary parts.

\subsection{Correcting the modified scalar curvature}\label{correction}

A small change in a conformal factor in $L^4$ controls the volume
measure, but gives no bound by itself on the modified scalar curvature.
Here is a choice of conformal factor that controls both.

We will often have a positive unit $L^4$ test $u$ with $\ebar_g(u)\to S$
and need a metric of positive modified scalar curvature with small $L^2$
scalar error. For smooth $u$ take the first weighted eigenfunction
\begin{equation}\label{correct}
 \lambda=\inf_{\substack{v\in C^\infty(M)\\v>0}}\frac{\ebar_g(v)}{\int u^2v^2\dg},\qquad
              6\mathcal L_g b=\lambda u^2 b,\qquad b>0,\quad\|b\|_4=1 .
\end{equation}
The same approximation applies to this quotient since $u$ is smooth and positive. Existence follows by compactness in $L^2$ on the individual manifold,
then taking the absolute value and using elliptic regularity and the
strong maximum principle. The identity
$\ebar_g(bf)-\lambda\int u^2b^2f^2\dg=6\int b^2|df|^2\dg$
gives simplicity. In particular $b$ varies continuously in the smooth
topology with the positive smooth weight, by the eigenvalue equation,
compactness and uniqueness.

The Yamabe inequality and the test $u$ give
\[
       \ybar\le \ebar_g(b)=\lambda\int u^2 b^2\dg\le\lambda\le \ebar_g(u).
\]
Thus $\|u^2-b^2\|_2^2=2-2\int u^2b^2\dg=o(1)$, which implies
$\|u-b\|_4=o(1)$. Testing the equation by $u$ gives
$\ebar_g(u,b)=\lambda\int u^3 b\dg\to S$, where $\ebar_g(\cdot,\cdot)$
denotes polarization. Consequently
\begin{equation}\label{corrected}
 \ebar_g(u-b)=o(1),\qquad
 \|\sbar_{b^2g}-S\|_{2,b^2g}=\|\lambda u^2-Sb^2\|_{2,g}=o(1).
\end{equation}
The new modified scalar curvature $\lambda u^2/b^2$ is positive. These
estimates are uniform in the original test via the displayed bounds.

For the bounded positive $H^1$ test below, $\|u\|_4\to1$ and
$\ebar_g(u)\to S$. Normalize and choose a positive smooth approximation
$\tilde u$ of unit $L^4$ norm on each manifold with
\[
 \|u-\tilde u\|_4+\ebar_g(u-\tilde u)^{1/2}=o(1).
\]
This is possible by smoothing in coordinate patches with a nonnegative
partition of unity. Each approximation can be as accurate as needed
for its own metric. Use $\tilde u$ in \eqref{correct}. The exact
scalar formula now reads $\sbar_{b^2g}=\lambda\tilde u^2/b^2$.
By \eqref{corrected} and the triangle inequality the estimates we
will need are
\[
 \|b-u\|_4+\ebar_g(b-u)^{1/2}+\|\sbar_{b^2g}-S\|_{2,b^2g}=o(1).
\]

\subsection{The scalar Green function}\label{scalgreen}
Normalize $G_p$ by $\mathcal L_g G_p=4\pi^2\delta_p$ and write
$G_{pq}=G_p(q)$. It is symmetric, positive, and under $g\mapsto v^2g$
it is divided by $v(p)v(q)$, by self-adjointness, the maximum
principle and \eqref{change}. The leading singularity $r^{-2}$,
$r=d_g(p,\cdot)$, is justified together with the spinor expansion
in \eqref{leading}. Thus $h_p=G_p^2g$ has $\sbar_{h_p}=0$
off $p$. Its Green function with pole $q\ne p$ is
$G_q/(G_{pq}G_p)$, tending to zero at the missing point.
The lower bound $\ybar$ holds on compactly supported tests in $h_p$
by \eqref{change}.

For either the compact or the punctured metric, with kernel $D_{px}$ and its own
volume measure $dv$ we use
\begin{equation}\label{weak}
 \vol\{p:D_{px}>u\}\le C u^{-2},\quad
 \int_E D_{px}\dv(p)\le C |E|^{1/2},\quad
 \int\frac{D_{px}^3}{(u+D_{px})^2}\dv(p)\le C/u .
\end{equation}
In fact testing the Green equation by $\min(D,u)$ bounds the
modified energy of this minimum by $24\pi^2u$ since the modified scalar curvature
is nonnegative. On the punctured space use $(\min(D,u)-\epsilon)_+$, which is compactly
supported, then let $\epsilon\downarrow0$. The energy inequality gives
$\ybar u^2\,\vol\{D_{px}>u\}^{1/2}\le24\pi^2u$, which proves the
first bound. Integration of the distribution function gives the second. For the third, a band $k\le D<2k$ contributes at most
$C\min(k/u^2,1/k)$. Sum over $k=2^nu$, $n\in\mathbb Z$.
If the distribution bound has an extra factor independent of $u$,
the dyadic sum retains the same factor.

For $E\subset M$ put
\[
        V_E(x)=\int_E G_{xz}\,dv_g(z),\qquad \mathcal L_gV_E=4\pi^2\mathbf1_E .
\]
These potentials are uniformly bounded. If $G_p\ge d>0$ on $E$,
then
\begin{equation}\label{dominate}
                       V_E\le (C/d) G_p\quad\text{on } M .
\end{equation}
The inequality holds on $E$ by boundedness and extends by the maximum
principle. More precisely the positive part of the difference vanishes
on $E$ and near $p$, so testing with it proves the claim even for
measurable $E$. The same comparison works with a positive potential
in place of $G_p$ if it is bounded below on $E$.

For pointwise evaluation, $V_E$ is continuous. Truncating the
kernel at height $u$ gives continuous potentials and a uniform
error $O(1/u)$ by \eqref{weak}. Its weak equation follows by
integration against smooth tests and uniqueness of the inverse
\cite[Theorem~16.13]{Dy}.

\subsection{A set on which the Green function is bounded below}

For any fixed $0<d<1/4$ there exist $\eta,\gamma>0$ such that,
for $\|\sbar_g-S\|_2\le\eta$ and all sufficiently large indices,
there is a set $R$ with
\begin{equation}\label{large}
        |R|_g\ge1-d,\qquad G_p(q)\ge\gamma\quad(p,q\in R,\ p\ne q).
\end{equation}
First we claim that for some $b>0$ and all sufficiently small
tolerances $\eta$, the set of poles $p$ satisfying
$|\{x:G_p(x)< b\}|_g>d$ has volume at most $d$ for all sufficiently
large $j$. If this fails, pass to a subsequence with
$\|\sbar_g-S\|_2\to0$ and thresholds $b_j\downarrow0$ for which the
exceptional poles have volume greater than $d$.
From $\int \sbar_gG_p\dg=24\pi^2$ and \eqref{weak},
\[
 \int\left| S\int G_p(x)\,dv_g(x)-24\pi^2\right|\,dv_g(p)
                         \le C\|\sbar_g-S\|_1 .
\]
Thus for all poles outside a set of volume $o(1)$, $\{G_p\ge b_0\}$ has volume
at least $d_0$ for fixed $b_0,d_0>0$, by \eqref{weak}. Choose an
exceptional pole among these. The function
\[
     \max\left(0,\min\left(1,\frac{\log(G_p/b_j)}{\log(b_0/b_j)}\right)\right)
\]
takes both extreme values on sets of fixed positive volume. Yet its
Dirichlet energy tends to zero, since testing the Green equation by
$1/G_p$ gives $\int|d\log G_p|^2\dg=\int \sbar_g\dg/6$.
For instance integrate $\lap\log G_p=\sbar_g/6-|d\log G_p|^2$
off a ball of radius $r$ about $p$. The boundary flux is $O(r^2)$
by \eqref{leading} and the same rescaled derivative estimates.
This contradicts \eqref{variance} with $u=1$.

Let $R$ consist of the nonexceptional poles for this threshold $b$. For any
two of them, $E=\{G_p\ge b,\ G_q\ge b\}$ has volume at least
$1-2d$. Now $V_E(q)\ge b(1-2d)$ and $V_E\le(C/b)G_p$
by \eqref{dominate}. This proves the pairwise bound \eqref{large}.

\section{The comparison at two poles}\label{sec:comparison}

The scalar Green function makes a punctured manifold on which one
chiral Dirac square is nonnegative in the Bochner formula. As in
the spinorial positive mass argument of Ammann and Humbert
\cite[pp.~3--4]{AH}, we transform a Dirac Green spinor to a
harmonic spinor on this space. We need information at a second
point, simultaneously for both chiralities. We first explain why
the same length bound holds on both sides.

\subsection{Dirac operators and their Green kernels}
Write $\Sigma=\Sigma^+\oplus\Sigma^-$ for the spinor bundle,
whose two summands have complex rank two. Write $D^\pm$ for
the chiral operators, suppressing the determinant class.
Let $\Gamma$ be the chirality involution and $\Cl$ Clifford multiplication
with $\Cl(X)^*=-\Cl(X)$, $\Cl(X)^2=-|X|^2$. On each half the
square of the coupled Dirac operator has the form
\begin{equation}\label{square}
 D^2=\nabla^*\nabla+s_g/4+\mathcal R^\pm,\qquad
 \mathcal R^\pm=-\pi i\Cl(\Phi^\pm),\quad
 \tr\mathcal R^\pm=0,\quad
 \|\mathcal R^\pm\|_{\op}=\pi\sqrt2\,|\Phi^\pm|_g .
\end{equation}
These identities follow from \cite[\S4, proof of Theorem 6]{GL}
and orientation reversal. The connections use the same determinant
connection throughout. The negative half has
$s_g/4+\mathcal R^-\ge\sbar_g/4>0$, hence $\ker D^-=0$.
In the index-zero case \eqref{index} gives $\ker D^+=0$ as well.
In the even case both curvature terms vanish, so both kernels
are zero directly. This also forces $\tau(M)=0$ in the even case
along the sequence. We have used no trivialization of $\Ld$.

We use $D=\sum_a\Cl(e_a)\nabla_{e_a}$ in orthonormal frames and
$\Cl(\Phi)=\sum_{a<b}\Phi_{ab}\Cl(e_a)\Cl(e_b)$.
The parallel involution $\Gamma$ has eigenspaces $\Sigma^\pm$
and anticommutes with Clifford multiplication. In the isometric
spinor identifications for $k=v^2g$ we have
\begin{align}
 \nabla^k_X\psi&=\nabla^g_X\psi
 -\tfrac12\Cl_g(X)\Cl_g(d\log v)\psi-\tfrac12 X(\log v)\psi ,
 \label{connection}\\
 D_k(v^{-3/2}\psi)&=v^{-5/2}D_g\psi .\label{dirac}
\end{align}
These are \cite[Proposition~60.2]{Wa}. The fixed determinant
connection contributes the same scalar term on both sides.

Define $\Psi_p(x):\Sigma_p\to\Sigma_x$ by $D\Psi_p=2\pi^2\delta_p I$.
Then $\Psi_p(q)^*=\Psi_q(p)$, and $\Psi_p(q)$ is divided by
$(v(p)v(q))^{3/2}$ under this change of metric, by \eqref{dirac}
with the volume change at the source. It interchanges the two
chiralities. For elliptic estimates on bundles we use
\cite[Remark~16.2, Theorems~16.1, 16.7, 16.13]{Dy}.

Here are the local facts about these kernels that we need. For
$r=d_g(p,x)$, in radial parallel frames,
\begin{equation}\label{leading}
 G_p(x)=r^{-2}+o(r^{-2}),\qquad
 \Psi_p(x)=-r^{-3}\Cl(\partial_r)+o(r^{-3}).
\end{equation}
We need uniformity in $p$ only for a fixed smooth metric. The
argument below works without local conformal flatness.
For clarity, cut off the two leading terms in a normal ball of fixed
radius. The point sources follow from $|S^3|=2\pi^2$. Both residuals
away from the sources are $O(r^{-2})$, with each further derivative
costing one power of $r^{-1}$. Indeed the radial divergence is
$3/r+O(r)$, and in radial frames the Dirac principal coefficients
differ from their Euclidean values by $O(r^2)$, with connection
coefficients $O(r)$. Thus the residuals are uniformly in $L^{4/3}$.
The scalar correction is bounded in $L^4$ by the energy inequality.
The spinor correction is bounded in $L^2$ by duality, since
elliptic regularity and the scalar Sobolev inequality bound
$D^{-1}\colon L^2\to L^4$. On annuli of radius $r$, rescale to a
fixed annulus and use the interior elliptic estimates
\cite[Proposition~16.6 and Remark~16.2]{Dy}. The suprema of
the corrections on a smaller annulus are $O(r^{-1}+1)$ and
$O(r^{-2}+r^{-1})$, respectively, by the rescaled norm and source
bounds. The same argument for the first derivatives costs one more
factor $r^{-1}$. This proves \eqref{leading}. The constants here
can depend on the individual metric and connection.

For example, the rescaled scalar residual is bounded with all
derivatives and the rescaled spinor residual is $O(r^{-1})$ with
all derivatives. Interior Sobolev estimates on nested annuli then
give the asserted bounds. The uniformity on small annuli follows
by absorbing the difference of the rescaled principal coefficients
from their Euclidean limits in the fixed interior estimate.

\subsection{Contractions and a fourth moment}

On $M\setminus\{p\}$ put $h_p=G_p^2g$. Its modified scalar curvature
vanishes, hence $s_{h_p}=\rho_{h_p}\ge0$. In the usual isometric
spinor identifications write
\[
 U_p^\pm(x)=G_p(x)^{-3/2}\Psi_p(x)|_{\Sigma_p^\mp}
                     :\Sigma_p^\mp\longrightarrow\Sigma_x^\pm .
\]
These maps are conformally invariant with the indicated identifications.
Their columns are harmonic spinors for $h_p$. Equation \eqref{square}
gives $\Delta_{h_p}|U_p^-v|^2\ge2|\nabla^{h_p}(U_p^-v)|^2$
for constant $v\in\Sigma_p^+$. Taking the limit at the end yields
$\|U_p^-\|_{\op}\le1$. The symmetry of both Green kernels gives
\begin{equation}\label{adj}
 U_p^+(x)=U_x^-(p)^*,\qquad
                    \|U_p^\pm(x)\|_{\op}\le1 .
\end{equation}

For a map $U$ between Hermitian planes, put
\[
 \av=\tfrac12\tr,\qquad
 \mathfrak w(U)=\av((UU^*)^2),\qquad \mathfrak w_p^\pm(x)=\mathfrak w(U_p^\pm(x)).
\]
Thus $\mathfrak w_p^+(q)=\mathfrak w_q^-(p)$, and $0\le \mathfrak w\le1$ on contractions. We use
the signed measures, extended by zero at $p$,
\begin{equation}\label{defmu}
             d\mu_p^\pm=\frac{\Delta_{h_p} \mathfrak w_p^\pm}{4\pi^2G_p}\dv_{h_p}.
\end{equation}
The superscripts label chirality. Write $\nu_+$ and $\nu_-$ for
the positive and negative parts of a signed measure $\nu$.

\begin{lemma}\label{lem:sign}
For $q\ne p$ the measures satisfy
\begin{align}
 &\mu_p^-\ge0,\qquad
 d(\mu_p^+)_-\le C G_p |\Phi^+|_g(1-\mathfrak w_p^+)\dg,\label{bad}\\
 &\int_M G_q\dd\mu_p^\pm=G_p(q)(1-\mathfrak w_p^\pm(q)),\qquad
                         \mu_p^-(M)\le1. \label{moment}
\end{align}
\end{lemma}
\begin{proof}
Let $U=U_p^\pm$, $H=UU^*$ and $V=s_{h_p}/4+\mathcal R^\pm_{h_p}$.
Using the trace of the covariant Hessian, $\Delta^\nabla U=VU$.
At a normal orthonormal frame the product rule gives
\[
 \Delta \mathfrak w(U)=2\av\sum_a(\nabla_aH)^2
       +4\av\Big(H\sum_a(\nabla_a U)(\nabla_a U)^*\Big)
       +4\av(VH^2).
\]
The first two terms are nonnegative. On the negative half $V\ge0$.
On the positive half use
$\tr(\mathcal R^+H^2)=\tr(\mathcal R^+(H^2-I))$ and $0\le H\le I$.
This bounds the negative part of $\Delta \mathfrak w$ by
$C|\Phi^+|_{h_p}(1-\mathfrak w)$. The powers of $G_p$ in \eqref{defmu}
give \eqref{bad}. The factor $1-\mathfrak w$ is essential.

We prove the moment assertion using a scalar integration formula.
Put $t=G_{pq}$, $h=h_p$ and $T=G_q/(tG_p)$. For every
nonnegative Borel function $\varphi$,
\begin{equation}\label{push}
 \int \varphi(T)|dT|_h^2\dv_h
       =4\pi^2\int_0^\infty\varphi(l)\dd l .
\end{equation}
Indeed, for $\varphi$ smooth and compactly supported in $(0,\infty)$
test $-\Delta_hT=4\pi^2\delta_q$ with the primitive
$\int_0^T\varphi(l)\,dl$. It vanishes near $p$ and is constant near
$q$. This identifies the pushforward measure and proves the formula.

For $\beta>0$ put
\[
 f=\frac{T}{\beta+T},\qquad
 H_\beta(l)=\frac{l^3}{(\beta+l)^2},\qquad
 H_\beta''(l)=\frac{6\beta^2l}{(\beta+l)^4},\qquad
 d\Lambda=\frac{H_\beta''(T)}{4\pi^2}|dT|_h^2\dv_h .
\]
Thus $\Lambda$ has mass one. If $F$ is bounded and smooth off $p$
and $T(\Delta_h F)_-$ is integrable, then
\begin{equation}\label{level}
 \int F\dd\Lambda=F(q)+\frac1{4\pi^2}
                  \int T f^2\Delta_h F\dv_h .
\end{equation}
To check the endpoints, $H_\beta(T)=T-2\beta+O_\beta(1/T)$ at $q$.
The derivative of the remainder with respect to $T$ is $O_\beta(T^{-2})$,
so by \eqref{leading} the distributional Laplacian is
$4\pi^2(\Lambda-\delta_q)$ in measure notation. Near $p$ cut
$H_\beta$ off below $\epsilon$ with transition on $[\epsilon,2\epsilon]$.
It vanishes to third order at zero. The extra second derivatives
are $O_\beta(\epsilon)$ on this interval, hence cost
$O_\beta(\epsilon^2)$ by \eqref{push}. Integrate by parts with this
cutoff and let $\epsilon\downarrow0$ monotonically, using the integrable
negative part.

Take $F=\mathfrak w_p^\pm$. The negative part condition follows
from \eqref{bad}, since $G_pG_q|\Phi^+|_g$ is integrable at the
two distinct poles on each fixed manifold. As $\beta\downarrow0$,
$\Lambda$ concentrates at $p$ by \eqref{push}, and $F\to1$ there.
Monotone convergence for the positive part gives the integral identity in \eqref{moment}, including absolute integrability. Since $G_q$
has a positive minimum away from its singularity, the measures are
finite. Integrate the identity for $\mu_p^-$ against
$\sbar_g(q)\,dv_g(q)/(24\pi^2)$, whose potential is one by
$\mathcal L_g1=\sbar_g/6$. This proves the mass bound.
\end{proof}

\subsection{A conformal test at every scale}
At $p,q$ use opposite output chiralities, in either order. Write
$U=U_p^\pm$, $V=U_q^\mp$, $\mathfrak w_p=\mathfrak w(U)$, $\mathfrak w_q=\mathfrak w(V)$ and
$\mathfrak w_0=\mathfrak w_p(q)=\mathfrak w_q(p)$. Keep $t,T$ as in Lemma~\ref{lem:sign}.
For $\beta>0$ set
\[
 h=h_p,\quad h'=T^2h=t^{-2}h_q,\quad
 f=\frac T{\beta+T}=\frac{G_q}{\lambda G_p+G_q},\qquad
 \lambda=t\beta.
\]

Pair the probability measure $\Lambda$ with the volume of this test,
\begin{equation}\label{meas}
 d\Lambda=\frac{6\beta^2T}{4\pi^2(\beta+T)^4}|dT|_h^2\dv_h,\qquad
 dK=\frac{6\beta^2}{\pi^2} f^4\dv_h .
\end{equation}

In Euclidean four-space with $T=|x|^{-2}$ the measures coincide.
Both are invariant under
$(h,T,\beta,f)\mapsto(h',1/T,1/\beta,1-f)$.
Writing $m=(\ybar/S)^2$, $\delta=1-m^2$, we have
\begin{equation}\label{mass}
 \Lambda(M)=1,\qquad \ebar_g(G_pf)=8\pi^2/\beta,\qquad K(M)\le m^{-1}.
\end{equation}

Indeed \eqref{push} gives
\[
 6\int|df|_h^2\dv_h
   =24\pi^2\int_0^\infty\frac{\beta^2}{(\beta+l)^4}\dd l
   =8\pi^2/\beta .
\]
Cutting $f$ off on $[\epsilon,2\epsilon]$ and $[R,2R]$ costs
$O_\beta(\epsilon+R^{-1})$ in squared cutoff gradients, by
\eqref{push} and $f=O_\beta(T)$ at zero. The gradient energy on
the two tails tends to zero. After multiplication by $G_p$ the
tests are Cauchy in $\ebar_g^{1/2}$ by \eqref{change} and hence
in $H^1(g)$. Their limit is $G_pf$. The bound for $K(M)$ follows by
applying the modified Sobolev inequality to this limit, using
$S^2=384\pi^2$.

Applying \eqref{level} and \eqref{moment} at the two ends gives
\begin{align}
 \int \mathfrak w_p\dd\Lambda-\mathfrak w_0&=t^{-1}\int G_q f^2\dd\mu_p,\label{a}\\
 1-\int \mathfrak w_q\dd\Lambda&=t^{-1}\int G_p[1-(1-f)^2]\dd\mu_q.\label{b}
\end{align}

Here $\mu_p,\mu_q$ have the indicated opposite output signs.
For the formula at $q$ the correctly normalized Green function in
$h_q$ is $1/(t^2T)$ and the parameter is $1/(t^2\beta)$.
The homothety from $h'$ to $h_q=t^2h'$ leaves $\Lambda$ unchanged.

\subsection{Flux for the singular vectors}

Choose orthonormal bases $a_i,b_i$ of the source planes at $p,q$
such that $U(q)a_i=\sqrt{w_i}\,b_i$,
$V(p)b_i=\sqrt{w_i}\,a_i$ for $i=1,2$.
Put $P_i=|Ua_i|^2$, $Q_i=|Vb_i|^2$. These are at most one.

The field $T^{3/2}Vb_i$ in $h$ has Dirac source $2\pi^2\delta_q b_i$
by \eqref{dirac}. Define the real one-form
\[
 \mathcal J_i(X)=\Re\langle\Cl_h(X)Ua_i,T^{3/2}Vb_i\rangle.
\]
The product rule and skew adjointness give
$\operatorname{div}_h\mathcal J_i^\sharp=-2\pi^2\sqrt{w_i}\,\delta_q$
on the punctured space. Test against the primitive used in
\eqref{push}, now with $\varphi=H_\beta''$. This gives, with
$\nu_T=\nabla^hT/|dT|_h$ where defined and any measurable
choice of a unit vector elsewhere,
\begin{equation}\label{flux}
  \sqrt{w_i}=\int\Re\langle\Cl(\nu_T)Ua_i,Vb_i\rangle
                                \sqrt{dK\,d\Lambda}.
\end{equation}

Indeed the integrand is
$H_\beta''(T)\mathcal J_i(\nabla^h T)\,dv_h/(2\pi^2)$.
To justify the test, approximate $H_\beta''$ by compactly supported
cutoffs in $(0,\infty)$. Absolute integrability follows by
Cauchy--Schwarz and \eqref{mass}. The geometric mean of the densities
vanishes at critical points. We identify unit vectors isometrically
when changing metrics. Three applications of Cauchy--Schwarz give
\begin{equation}\label{cs}
 w_i\le\int P_i\dd\Lambda\int Q_i\dd K,\qquad
 m^2 w_i^2\le\int P_i^2\dd\Lambda\int Q_i^2\dd\Lambda,\qquad
 w_i\le\int P_iQ_i\dd K .
\end{equation}
The middle inequality follows by first bounding $w_i$ by
$m^{-1}\int P_iQ_i\dd\Lambda$.

\begin{lemma}\label{lem:compare}
If $\mathfrak w_0\ge 4/5$, then for all sufficiently large indices
\begin{equation}\label{comp}
 c_*\int G_p[1-(1-f)^2]\dd\mu_q
       \le\int G_q f^2\dd\mu_p+\delta t
\end{equation}
with $c_*>0$ absolute, for either assignment of the signs.
\end{lemma}
\begin{proof}
We have $w_i^2\ge2\mathfrak w_0-1\ge3/5$. Put
$p_i=\int P_i^2\,d\Lambda$, $q_i=\int Q_i^2\,d\Lambda$.
By \eqref{cs} both $p_i$ and $q_i$ are positive. As $p_i,q_i\le1$,
\[
 p_i\ge m^2 w_i^2/q_i\ge m^2 w_i^2+c_*(1-q_i)
\]
with $c_*=1/4$ for large $j$. The sum of the squares of the diagonal
entries of a Hermitian matrix is at most the trace of its square.
Thus $(p_1+p_2)/2\le\int \mathfrak w_p\,d\Lambda$, with the same inequality
at $q$. Averaging the bounds on $p_i$ therefore gives
$\int\mathfrak w_p\,d\Lambda\ge m^2\mathfrak w_0+
c_*(1-\int\mathfrak w_q\,d\Lambda)$ since
$\mathfrak w_0=(w_1^2+w_2^2)/2$. Apply \eqref{a}--\eqref{b}
and use $(1-m^2)\mathfrak w_0\le\delta$.
\end{proof}

\section{Summing the curvature error}\label{sec:cap}

Fix a pole $r$ and write $U=G_r$, $\bar h=U^2g$,
$H_{px}=G_p(x)/(U(p)U(x))$. In Sections~\ref{sec:cap} and \ref{sec:pairs}, $U$ denotes the
scalar function, and $\ell\ge1$ in a weight is a real cutoff.
Fix $0<a<b$ and put
\[
 \mathcal B_1=\{a/2\le U\le 2b\},\qquad
 \mathcal B_0=\mathcal B_1\cap\{\mathfrak w_r^-\ge4/5\}.
\]
We will prove
\begin{equation}\label{cap}
 \sup_{\ell\ge1}\limsup_{j\to\infty}
 \int_{\mathcal B_0}\int \min(G_p,\ell U)\dd(\mup)_+\dv_g(p)\le C .
\end{equation}
The supremum is outside the limit. The pole and sets may depend on $j$,
and constants may depend on $a,b,B$.

The integral estimated in \eqref{comp} is signed.
We first retain its exact weight. A second use of the flux bounds
the loss of length on the regions where the negative part might
accumulate. Together these give \eqref{cap}. If $\Phi=0$, both
measures are nonnegative and \eqref{cap} already follows from
\eqref{signed}. In that case one still needs \eqref{kloss} for the
selection of pairs.

Apply \eqref{weak} in both $g$ and $\bar h$. Since the two volumes
are comparable on $\mathcal B_1$ and $G_p(x)=U(p)U(x)H_{px}$, we obtain
\begin{equation}\label{weak2}
 |\{p\in \mathcal B_1:G_p(x)>u\}|_g
            \le C u^{-2}\min(1,U(x)^2).
\end{equation}

\subsection{The signed bound and a separate length estimate}

Apply \eqref{comp} to $(r^-,p^+)$ with $\lambda=\ell$,
where the signs specify output. Multiplying by $\ell$ gives the weight
\[
 b_\ell(p,x)=\ell U(x)\left[1-\left(\frac{\ell U(x)}{\ell U(x)+G_p(x)}\right)^2\right],
 \quad
 \tfrac12\min(G_p,\ell U)\le b_\ell\le2\min(G_p,\ell U).
\]
By \eqref{weak2} and the dyadic estimate in \eqref{weak},
\[
 \int_{\mathcal B_1}\frac{G_p(x)^3}{(\ell U(x)+G_p(x))^2}\dv_g(p)
       \le \frac{C\min(1,U(x)^2)}{\ell U(x)}\le C/\ell .
\]
Integrating against $\mu_r^-$ and using its mass bound yields
\begin{equation}\label{signed}
 \int_{\mathcal B_0}\int b_\ell(p,x)\dd\mup(x)\dv_g(p)\le C(1+\delta \ell).
\end{equation}
For each fixed index the integrated negative part is finite.
Indeed $b_\ell\le 2\ell U$, and by \eqref{bad} and \eqref{weak}
its integral is bounded by $C\ell\|\Phi^+\|_\infty\|U\|_1$,
using $\int G_p(x)\,dv_g(p)\le C$. The comparison then bounds
the positive part. This justifies the signed integration. The next
step replaces the metric-dependent bound by a uniform one.

For the same ordered pair use $\beta=s\ge1$, so that $T=H_{px}$
and $\lambda=sU(p)$. Denote the measures by $\Lambda_s^p,K_s^p$.
We claim
\begin{equation}\label{kloss}
 \int_{\mathcal B_0}\int(1-\mathfrak w_p^+(x))\dd K_s^p(x)\dv_g(p)
                  \le C(s^{-1}+\delta).
\end{equation}
Use the source bases of Section~\ref{sec:comparison}. With
$P_i=|U_r^-a_i|^2$ put $e_i=\int P_i\,d\Lambda_s^p-w_i\ge0$.
The first estimate of \eqref{cs} gives
\[
 \int(1-Q_i)\dd K_s^p\le m^{-1}-\frac{w_i}{w_i+e_i}
                            \le C(\delta+e_i).
\]

Here $e_i\ge0$ follows by \eqref{level} for $P_i$, since the
negative output has subharmonic squared length. The lower bound
$w_i^2\ge3/5$ holds throughout $\mathcal B_0$. By Jensen and the same
diagonal inequality as in Lemma~\ref{lem:compare},
\begin{align*}
 \sum_i w_i e_i
 &\le\frac12\sum_i\left(\int P_i^2\dd\Lambda_s^p-w_i^2\right)
 \le\int\mathfrak w_r^-\dd\Lambda_s^p-\mathfrak w_r^-(p)\\
 &=\frac1{U(p)}\int\frac{G_p(x)^3}{(sU(p)U(x)+G_p(x))^2}
                                                   \dd\mu_r^-(x).
\end{align*}
The last line is \eqref{a}. Its integral over $\mathcal B_0$ is at most
$C/s$ by \eqref{weak2} and $\mu_r^-(M)\le1$. In particular this
bound is independent of the bases chosen for different $p$.
Finally $1-\mathfrak w_p^+\le(1-Q_1)+(1-Q_2)$ by the diagonal inequality
and $1-Q_i^2\le2(1-Q_i)$. This proves \eqref{kloss}.
All summed estimates are basis independent.

\subsection{Control of the negative part}

By \eqref{bad} we must bound
\begin{equation}\label{cost}
 \int_{\mathcal B_0}\int |\Phi^+|_g\,G_p\min(G_p,\ell U)(1-\mathfrak w_p^+)\dv_g(x)\dv_g(p).
\end{equation}
For $H_{px}<1$ we have $G_p(x)\le 2bU(x)$.
At each $x$, integration of $G_p(x)^2$ over these $p$ costs
at most $C(1+\log_+ U(x))$ by \eqref{weak} and unit volume.
This function is uniformly bounded in $L^2(g)$ by the same distribution
bound for $U$. Cauchy--Schwarz gives a uniform contribution.

On $s\le H_{px}<2s$ for $s=2^n$, $n\ge0$, change the $x$ volume
to $\bar h$. Exactly
\[
 |\Phi^+|_g G_p^2\dv_g(x)=U(p)^2 |\Phi^+|_{\bar h}H_{px}^2\dv_{\bar h}(x).
\]
On this band $K_s^p$ has density comparable with $s^2$ relative to
$\bar h$, and $\min(1,\ell U/G_p)\le C\min(1,\ell/s)$.
For the product measure $dv_g(p)\,s^2dv_{\bar h}(x)$ restricted
to $p\in \mathcal B_0$ and this band, we have
\[
 \iint |\Phi^+|_{\bar h}^2\,s^2\dv_{\bar h}(x)\dv_g(p)\le C B^2 .
\]
Indeed $dv_g(p)\le C\,dv_{\bar h}(p)$ on $\mathcal B_0$, and for each
$x$ the $p$-volume in $\bar h$ is at most $C/s^2$. Now
\eqref{kloss} and $(1-\mathfrak w)^2\le1-\mathfrak w$ bound the contribution to
\eqref{cost} by
\[
             C B\min(1,\ell/s)(s^{-1/2}+\sqrt\delta).
\]
Summing over $s=1,2,4,\ldots$ gives
$C B(1+(1+\log \ell)\sqrt\delta)$. Combining with \eqref{signed}
and the bounds for $b_\ell$ proves \eqref{cap}. In particular, taking
$j\to\infty$ at each fixed cutoff removes the last error.

\section{Finding two poles with almost unitary kernels}\label{sec:pairs}

A defect of the kernel at $q$ is measured by the positive measure
$\mu_q^-$. We show that if the defect persists on a set of poles of
positive volume, it forces a definite contribution to \eqref{cap}
on each of arbitrarily many disjoint ranges of $G_{pq}$.
Keep $r,U,\mathcal B_0,\mathcal B_1,a,b$ from Section~\ref{sec:cap}.

\begin{proposition}\label{prop:loss}
Suppose $D\subset\{a\le G_r\le b,\ \mathfrak w_r^-\ge 99/100\}$. Then
\[
 \int_D\int_M G_q(z)(1-\mathfrak w_q^-(z))\dv_g(z)\dv_g(q)\longrightarrow0 .
\]
\end{proposition}

\begin{proof}
Suppose otherwise. Truncate $G_q$ using \eqref{weak}. There are
fixed $0<l<L_*$, $d>0$ and subsets $D_0\subset D$ of volume at
least $d$ such that for each $q\in D_0$,
\begin{equation}\label{defect}
 E_q=\{l\le G_q\le L_*\},\qquad
      \int_{E_q}G_q(1-\mathfrak w_q^-)\dg\ge d .
\end{equation}
Indeed the discarded parts cost at most $l+C/L_*$ in each row,
and the full row integrals are uniformly bounded.

\paragraph{Choosing pairs.}
For every sufficiently large $s$ and all sufficiently large $j$ there
is a set $\mathcal P_s$ of pairs of product $g$-volume at least
$c/s^2$ satisfying
\begin{equation}\label{pairs}
 \begin{gathered}
 q\in D_0,\quad p\in \mathcal B_0,\quad \mathfrak w_q^-(p)\ge4/5,\quad
 d_1 s\le G_p(q)\le d_2s ,\\
 |\{z\in E_q:G_p(z)<l/2\}|_g\le d/(2L_*).
 \end{gathered}
\end{equation}
Here $c,d_1,d_2>0$ are fixed. We detail how the two output signs
are handled.

Use $(r^-,q^+)$ at $\beta=s$, considering $p$ as the integration
variable. For a compactly supported smooth function $F$ in $\bar h$
with $\int(|\Delta_{\bar h} F|+|dF|_{\bar h}^2)\,dv_{\bar h}\le C$
and $|F|\le1$, the averaging identity gives
\begin{equation}\label{osc}
 \int_{D_0}\int |F(p)-F(q)|^2\dd\Lambda_s^q(p)\dv_g(q)\le C/s .
\end{equation}
In fact apply \eqref{level} to the squared difference, whose value at
$q$ is zero. The multiplier in the integral is
$H_{qx}^3/(s+H_{qx})^2$. Integrate in $q$ by \eqref{weak}, using
$dv_g(q)\le C\,dv_{\bar h}(q)$ on $D_0$.

Take $F=\chi(U)$ and $F_z=\chi(U)\varphi(G_z)$, with smooth
$[0,1]$-valued cutoffs $\chi=1$ on $[a,b]$, supported in $[a/2,2b]$,
and $\varphi=0$ below $l/2$, $\varphi=1$ above $l$.
They satisfy the derivative bound uniformly. Indeed, for any
scalar Green function $G$,
\[
 \int_{\{G\le b'\}}|dG|^2\dg\le4\pi^2 b',\qquad
 \Delta_g G=\sbar_gG/6\ \text{off its pole},\qquad
 \int\sbar_g G\dg=24\pi^2 .
\]
These follow by testing with $\min(G,b')$ and with one.
Use the product rule, Cauchy--Schwarz and
$\Delta_{\bar h}F=U^{-2}(\Delta_gF+2\langle d\log U,dF\rangle_g)$
on the band of $U$. Integrate \eqref{osc} for $F_z$ also in $z$
against $dv_g(z)$. Where the second line of \eqref{pairs} fails,
the integral of the squared difference in $z$ is at least $d/(2L_*)$.
Thus, outside a set of $q$ of volume $O(1/s)$, the restrictions
$p\in \mathcal B_1$ and the second line of \eqref{pairs} together cost at
most $1/20$ in $\Lambda_s^q$.

On the other hand $\int \mathfrak w_r^-\dd\Lambda_s^q\ge \mathfrak w_r^-(q)$ by
\eqref{level}, so the condition $\mathfrak w_r^-(p)\ge4/5$ costs at most
$1/20$. A fixed interval $l_1s\le H_{qp}\le l_2s$, $0<l_1<l_2$,
costs another $1/20$ by \eqref{push} and \eqref{meas}, for suitable fixed $l_1,l_2$. Denote the remaining set by
$B_q$. It has $\Lambda_s^q$-mass at least $17/20$.
Each $w_i^2\ge 2\mathfrak w_r^-(q)-1\ge0.98$. Splitting \eqref{flux}
over $B_q$ and its complement gives
\[
           0.98^{1/4}\le \sqrt{K_s^q(B_q)}+\sqrt{3/(20m)} .
\]
In particular $K_s^q(B_q)$ is bounded below. The density there
relative to $dv_g(p)$ is at most $Cs^2$. The pairs so obtained have
product volume at least $c'/s^2$ and $d_1s\le G_{pq}\le d_2s$,
where $G_{pq}=G_p(q)$.

It remains to enforce $\mathfrak w_q^-(p)\ge4/5$. Reverse the integration
variables. On the same band $K_s^p$ has density at least $cs^2$
relative to $dv_g(q)$, since $H_{pq}=H_{qp}$ and $U(q)\ge a$.
Now $\mathfrak w_q^-(p)=\mathfrak w_p^+(q)$, so \eqref{kloss} bounds the volume of
the excluded pairs by $Cs^{-2}(s^{-1}+\delta)$. This proves
\eqref{pairs} after increasing the lower thresholds for $s,j$.

\paragraph{Summation over disjoint bands.}
For such a pair let $E=E_q\cap\{G_p\ge l/2\}$. At least $d/2$ of
\eqref{defect} remains on $E$. The potential $V_E$ of Section~\ref{scalgreen}
is bounded by \eqref{weak} and satisfies
$V_E\le C_l\min(G_p,G_q)$ everywhere. This
is \eqref{dominate} at each of the two poles. By positivity and \eqref{moment},
\[
  \int\min(G_p,G_q)\dd\mun\ge c_l\int V_E\dd\mun
             =c_l\int_E G_q(1-\mathfrak w_q^-)\dg\ge c>0 .
\]
Apply \eqref{comp} to $(p^+,q^-)$ at $\beta=1$.
This is permissible since $\mathfrak w_p^+(q)=\mathfrak w_q^-(p)\ge4/5$.
With $t=G_{pq}\ge1$ the weight on the left is at least
$\min(G_p,G_q)/(2t)$. Multiplying by $t^3$ gives
\begin{equation}\label{sum}
 c t^2\le\int \frac{t^3G_q(x)^3}{(tG_p(x)+G_q(x))^2}
                       \dd(\mup)_+(x)+\delta t^4 .
\end{equation}

Fix $k$ and use $s_i=s_0D_*^{i-1}$, $1\le i\le k$, with
$D_*>d_2/d_1$. Integrate \eqref{sum} over the disjoint sets
$\mathcal P_{s_i}$. The left side is at least $c'k$.
At fixed $p,x$ the integral of the kernel in $q$ over all of $M$
is at most $CG_p(x)$. Indeed with
$T_x(q)=G_q(x)/(G_p(q)G_p(x))$ it is
\[
 G_p(x)\int\frac{T_x(q)^3}{(1+T_x(q))^2}\dv_{h_p}(q)\le CG_p(x)
\]
by \eqref{weak} in $h_p$. On the chosen sets $t\le d_2s_k$ and
$q\in D$. The kernel is bounded by $t^3G_q(x)$, so this integral
is also at most $C_k V_D(x)\le C'_k U(x)$ by \eqref{dominate} since $U\ge a$ on $D$. Together the bounds give $C\min(G_p(x),\ell_k U(x))$
with $C$ independent of $k$ and $1\le\ell_k<\infty$ fixed before the
limit in $j$. Now \eqref{cap} bounds the limit superior of the
integral on the right of \eqref{sum} independently of $k$.
The last error is at most $C_k\delta\to0$. This contradicts the
lower bound for arbitrarily large $k$.
\end{proof}

\section{An approximate Killing frame}\label{sec:frame}

Our next task is to choose a single metric $h$ in which the spinors
from two poles can be added. The coefficients of the two summands
will be $\sqrt f$ and $\sqrt{1-f}$. Their derivatives give just the
Clifford term in the Killing equation. The remaining derivatives
are controlled by the loss of length.

For any smooth unit-volume representative put
\[
       I(g)=\iint\mathfrak w_p^-(q)\dv_g(p)\dv_g(q),
         \qquad \kappa=\alpha/2,\qquad \alpha=\sqrt{S/12}.
\]
By \eqref{adj}, using the positive output gives the same integral.
Only the volume measures in $I(g)$ change with the representative.
Recall $J$ from \eqref{aff}.

\begin{proposition}\label{prop:frame}
There exist fixed $\eta_0,c_0>0$ such that along any subsequence of unit-volume metrics $g$
with $\sbar_g>0$, $\|\sbar_g-S\|_2\le\eta_0$ and $I(g)\ge1-10^{-4}$
there are smooth unit-volume metrics $h$ in the same classes with
\[
 J(g,h)\ge c_0,\qquad \sbar_h>0,\qquad
 \|\sbar_h-S\|_2=o(1),\qquad I(h)\to1 .
\]
They carry smooth complex bundle maps $W:M\times\C^4\to\Sigma_h$
whose columns have length at most one, and
\begin{equation}\label{frame}
 \|W^*W-I_4\|_2+\|\nabla^hW-\kappa\Cl_h(\cdot)W\|_2=o(1).
\end{equation}
\end{proposition}

\begin{proof}
\emph{Choice of poles.}
Take $d=1/20$ in \eqref{large}, denote the lower bound there by $\gamma_d$ and take its scalar tolerance as $\eta_0$.
By averaging choose $r\in R$ with
$\int(1-\mathfrak w_r^-)\,dv_g\le10^{-4}/|R|_g$.
Remove from $R$ the set where $\mathfrak w_r^-<99/100$ and the set where
$G_r>b$ for a fixed sufficiently large $b$. The remaining set
$D$ has volume at least $4/5$ by Markov's inequality and
\eqref{weak}. It satisfies the hypothesis of
Proposition~\ref{prop:loss} with $a=\gamma_d$.
In particular $\int_{D^2}(1-\mathfrak w_p^-(q))\,dv_g(p)\,dv_g(q)=o(1)$.
Using \eqref{adj} and the weak bound for $G$ we can choose the
same $p,q\in D$ with
\[
            \gamma_d\le t=G_{pq}\le C,\qquad \mathfrak w_p^\pm(q)\to1 .
\]
Thus all singular values for both assignments of the signs tend to one.

\paragraph{The conformal test.}
Use $\beta=1$ in Section~\ref{sec:comparison} and write
\[
 f=\frac T{1+T},\quad k=\kappa^{-2}f^2h_p=u^2g,\quad
 u=\frac{G_pG_q}{\kappa(tG_p+G_q)},\quad
 B_T=\frac{d\Lambda}{dK}=\frac{|dT|_{h_p}^2}{4T^3}.
\]
We have $dv_k=dK$, $\ebar_g(u)=S$ by \eqref{mass}, and
$\sbar_k\ge0$ off the poles by concavity of $f$ as a function of
the harmonic $T$. On $D$, $u\ge\gamma_d/(\kappa(C+1))$.
For each sign use the two singular bases in \eqref{flux}.
Write $U_i=U_p^\pm a_i$ and $V_i=U_q^\mp b_i$. Then
\begin{align}
 &K(M)\to1,\qquad
 1-|U_i|^2,\quad 1-|V_i|^2,\quad \sqrt{B_T}-1
                        \longrightarrow0\quad\text{in } L^2(k),\label{align}\\
 &\sqrt{B_T}\Cl(\nu_T)U_i-V_i,\qquad
   \sqrt{B_T}\Cl(\nu_T)V_i+U_i\longrightarrow0\quad\text{in } L^2(k).
 \label{align2}
\end{align}
Indeed \eqref{cs} gives $\int P_iQ_i\,dK\ge w_i\to1$.
Equation \eqref{flux} gives $\int\sqrt{B_T}\,dK\ge\sqrt{w_i}$
and each squared difference in \eqref{align2} has integral at most
$1+K(M)-2\sqrt{w_i}$. In particular $\Lambda$ and $K$ differ by
$o(1)$ in total variation.

\paragraph{The derivative estimate for both signs.}
This step requires care because \eqref{bad} gives only one positive
measure. Put $Z=U_p^\pm$ and $P=\av(ZZ^*)$. In $h_p$ the square
formula gives
\[
 \Delta P\ge 2\av((\nabla Z)^*\nabla Z)
                -C |\Phi^+|_{h_p}(1-P).
\]
For the negative output one can omit the last term. For the positive
output this follows by taking the trace against $ZZ^*-I$ as in
Lemma~\ref{lem:sign}. From \eqref{align} we have
$\int(1-P)\,dK+\int(1-P)\,d\Lambda=o(1)$.
The specific weight $f^3$ gives
\begin{equation}\label{transfer}
 \left|\int f^3\Delta P\dv_{h_p}\right|
   \le4\pi^2\int (1-P)\dd\Lambda=o(1).
\end{equation}
In fact for $F(l)=l^3/(1+l)^3$ we have
$F''(l)=6l(1-l)/(1+l)^5$, hence $|F''(l)|\le6l/(1+l)^4$.
Move the Laplacian to $F(T)$ after replacing $P$ by $P-1$.
For justification use smooth cutoffs in $T$ at levels $\epsilon$
and $R'$ with transition bands $[\epsilon,2\epsilon]$ and
$[R',2R']$. Their derivatives of order $i=1,2$ cost at most a
constant times the band scale to power $-i$. By \eqref{push},
the extra absolute integrals are $O(\epsilon^2+1/R')$.
The curvature error is integrable and tends to zero since
\[
 \int f^3 |\Phi^+|_{h_p}(1-P)\dv_{h_p}
 \le B\left(\int f^6(1-P)^2\dv_{h_p}\right)^{1/2}=o(1)
\]
by $f\le1$ and $dv_k=\kappa^{-4} f^4dv_{h_p}$. These estimates
also justify passage to the limit for the nonnegative terms by
Fatou's lemma. We obtain, with $h'=T^2h_p$,
\begin{equation}\label{grad}
 \int f^3|\nabla^{h_p}U_i|^2\dv_{h_p}
 +\int(1-f)^3|\nabla^{h'}V_i|^2\dv_{h'}=o(1).
\end{equation}
For the second estimate interchange $h_p,T$ with $h',1/T$.
The scalar curvature, twisting curvature and volume in the argument
transform by the corresponding homothety of $h_q$.

\paragraph{The four complex columns.}
In each assignment form two spinors in the full bundle by
\[
                 Z_i=\sqrt f\,U_i+\sqrt{1-f}\,V_i .
\]
The summands have opposite chirality. Within either assignment the
Gram matrix tends to $I_2$ in $L^2(k)$, since $U^*U,V^*V\le I_2$
and their traces tend to two in $L^2(k)$. For columns of different
assignments the only cross terms are
$\sqrt{f(1-f)}(\langle U_i,V'_j\rangle+\langle V_i,U'_j\rangle)$.
Replace each $V$ by $\Cl(\nu_T)U$ using \eqref{align}--\eqref{align2}.
The two terms cancel by skew adjointness.

By \eqref{connection} the scalar derivative of $\sqrt f$ cancels
the scalar term in the connection change from $h_p$ to $k$.
From $f=T/(1+T)$ and \eqref{meas},
$\sqrt f\,|d\log f|_k=2\kappa\sqrt{1-f}\sqrt{B_T}$. Likewise $\sqrt{1-f}|d\log(1-f)|_k=2\kappa\sqrt f\sqrt{B_T}$, with the opposite gradient direction. Hence
\begin{align*}
 \nabla_X^k(\sqrt f\,U_i)
 &=\sqrt f\,\nabla_X^{h_p}U_i
 -\kappa\sqrt{1-f}\Cl_k(X)\sqrt{B_T}\Cl(\nu_T)U_i,\\
 \nabla_X^k(\sqrt{1-f}\,V_i)
 &=\sqrt{1-f}\,\nabla_X^{h'}V_i
 +\kappa\sqrt f\,\Cl_k(X)\sqrt{B_T}\Cl(\nu_T)V_i .
\end{align*}
The first terms have squared $L^2(k)$ norms controlled by
$\kappa^{-2}$ times \eqref{grad}, with the covector index summed.
The remaining terms give $-\kappa\Cl_k(\cdot)Z_i+o_{L^2}(1)$.
Apply $\Gamma$ to change the sign of the Killing constant.

\paragraph{Correction of the metric.}
By \eqref{mass} and \eqref{align}, the positive bounded $H^1$ test
$u$ has $\|u\|_4\to1$ and $\ebar_g(u)=S$. Apply
Section~\ref{correction} and put $h=b^2g$. Then
\[
 \|b-u\|_4+\ebar_g(b-u)^{1/2}+\|\sbar_h-S\|_{2,h}=o(1),
                   \qquad \sbar_h>0 .
\]
Thus $v=b/u$ has $\|v-1\|_{4,k}+\|dv\|_{2,k}=o(1)$ by
$\sbar_k\ge0$. Here $u$ is bounded above and away from zero
on each individual manifold, by the local expansions. The energy
identity \eqref{change} applied to a cutoff times $v-1$ gives
$6\|dv\|_{2,k}^2\le\ebar_g(b-u)$ in the limit. Indeed the right
side converges in the energy norm after cutting off $b-u$ on
balls shrinking to the poles, since $b-u$ is bounded at this index
and the cutoff costs $O(r^2)$ in Dirichlet energy. Use Fatou on
the left.
Cut the columns off smoothly to $1/2\le v\le2$,
leaving them unchanged near $v=1$. Formula \eqref{connection} bounds
the extra errors by $C(|dv|_k+|v-1|)$ on this band, where the two
metrics are comparable. The discarded $h$-volume is $o(1)$.
Cutoffs at the poles cost arbitrarily little on the individual smooth
metric because squared cutoff gradients integrate to $O(r^2)$
on balls of radius $r$. This proves \eqref{frame}. All cutoffs
have values in $[0,1]$.

\paragraph{The overlap and the average length.}
On a subset $D'\subset D$ of volume bounded below in $g$ we have
fixed upper and positive lower bounds on $b$, by the lower bound
on $u$ there and the $L^4$ estimates. Thus $J(g,h)\ge c_0>0$,
$|D'|_h\ge c_1>0$ and
\begin{equation}\label{seed}
          \int_{D'\times D'}(1-\mathfrak w_p^-(q))\dv_h(p)\dv_h(q)=o(1).
\end{equation}
The following argument uses positivity only for $\mu_p^-$.
In $h$ choose the set $R$ of \eqref{large} with
$d<c_1/2$, and put $E=D'\cap R$. By \eqref{weak}, \eqref{seed}
holds on $E^2$ with the additional weight $G_p(q)$ computed in $h$.
The potential $V_E$ is at least $\gamma_d|E|_h$ on $R$, hence
$V_R\le C_d V_E$ everywhere by \eqref{dominate} and its potential version.
For $p\in E$ integrate this against $\mu_p^-\ge0$ in $h$ and use
\eqref{moment}. Dividing by $\gamma_d$ on $E\times R$ gives
$\int_{E\times R}(1-\mathfrak w_p^-(q))\,dv_h(p)\,dv_h(q)=o(1)$.
There is therefore an $r\in E$ with
$\int_R(1-\mathfrak w_r^-)\,dv_h=o(1)$. Remove from $R$ the set where
$\mathfrak w_r^-<99/100$ and an upper tail of $G_r$ of volume at most $d$.
Proposition~\ref{prop:loss} applied in $h$ to the remaining set,
of volume at least $1-2d-o(1)$, gives vanishing loss there
integrated over the second variable in $R$ by $G_p(q)\ge\gamma_d$.
Consequently $\limsup(1-I(h))\le 3d$. Let $d\downarrow0$.
\end{proof}

We will call a sequence of unit-volume metrics $h$ \emph{framed}
if $\sbar_h>0$, $\|\sbar_h-S\|_{2,h}=o(1)$, $\ybar\to S$, and
there are maps $W$ with the column bound and estimate \eqref{frame}.
No pointwise invertibility of $W$ is asserted.

\section{Round conformal factors for overlapping metrics}\label{profiles}

A frame supplies five functions on $M$. We use them twice.
First they realize the round conformal factors as near-minimizers.
Then they serve as variations of an \emph{arbitrary} overlapping
near-minimizer. This second step adapts the balanced variations of Frank and Lieb
\cite[\S3, (3.4)--(3.6)]{FL}. Here the manifold
varies with $j$ and the comparison map need only have small integral
errors in its first derivatives.

\begin{proposition}\label{profile}
For each framed sequence $h$ there are smooth maps $x_j:M_j\to\Sp$
with $(x_j)_*dv_h\rightharpoonup d\sigma$ and, for every smooth
$F$ on $\Sp$,
\begin{equation}\label{pullback}
 \big\||d(F\circ x_j)|_h^2-|dF|_*^2\circ x_j\big\|_1=o(1),
       \qquad \ebar_h(F\circ x_j)\to E_*(F).
\end{equation}
If $v_j\ge0$, $\|v_j\|_{4,h}=1$, $\ebar_h(v_j)\to S$ and
$\int v_j^2\dvh\ge c>0$, then on a subsequence there is a fixed
$b\in\R^5$, $|b|<1$, for which
\begin{equation}\label{classification}
 \|v_j-\lambda_b\circ x_j\|_{4,h}
       +\|v_j-\lambda_b\circ x_j\|_{H^1(h)}\to0,\qquad
 \lambda_b(x)=\frac{1-|b|^2}{|x+b|^2}.
\end{equation}
\end{proposition}

\subsection{Five coordinates from the chirality involution}
One issue is specific to a complex frame. Conjugating $\Gamma$
by $W$ gives a Hermitian matrix of size four. To get a map to
a four-sphere we must first locate a \emph{fixed} real five-plane
in the space of such matrices.

Use the real Euclidean space $\mathcal H$ of Hermitian $4\times4$
matrices with inner product $\frac14\Re\tr(AB)$. For the frame in
\eqref{frame} put
\[
             X=W^*\Gamma W,\qquad
             \theta(V)=W^*\Gamma\Cl(V)W .
\]
For a unitary $W$ and an orthonormal tangent frame $e_i$, the
five matrices $X,\theta(e_1),\ldots,\theta(e_4)$ are orthonormal.
Indeed the original matrices are pairwise anticommuting Hermitian
involutions. The distance to the unitary group is bounded by
$|W^*W-I_4|$ in Hilbert--Schmidt norm, so the Gram matrix differs
from $I_5$ by $o(1)$ in $L^2$. All five matrices are bounded.
The Clifford relations and \eqref{frame} give
\begin{equation}\label{dX}
        dX=\alpha\theta+o_{L^2}(1),\qquad
        \nabla\theta=-\alpha Xh+o_{L^2}(1).
\end{equation}
For the second identity the main term in directions $U,V$ is
$\kappa W^*\Gamma(\Cl(U)\Cl(V)+\Cl(V)\Cl(U))W$.

Define an endomorphism of $\mathcal H$ by
\[
     \Pi=X\otimes X+\sum_{i=1}^4\theta(e_i)\otimes\theta(e_i),
       \qquad (Z\otimes Z)B=\langle Z,B\rangle Z .
\]
It is independent of the tangent frame. Its derivative has $L^2$
norm $o(1)$ because the main terms of \eqref{dX} cancel.
By \eqref{variance} with $u=1$ in $h$ each entry differs from its mean by $o(1)$
in $L^2$. Pointwise the distance from $\Pi$ to the compact set of
orthogonal rank-five projections is at most $C|W^*W-I_4|$ by unitary
approximation. Thus for a constant rank-five projection $\Pi_0$
we have $\|\Pi-\Pi_0\|_2=o(1)$, choosing a closest projection to
the mean. Since $\Pi$ acts on each of the five matrices as the
identity up to $o_{L^2}(1)$, the same holds for $\Pi_0$.

Identify the range of $\Pi_0$ isometrically with $\R^5$.

From here on $X,\theta$ denote the projections to this plane and
$X_a,\theta_a$ their components in a fixed orthonormal basis.
The square matrix with columns $X,\theta(e_1),\ldots,\theta(e_4)$
has column Gram matrix $I_5+o_{L^2}(1)$. The same is true of its
row Gram matrix by singular values. Thus
\begin{align}
 |X|^2&=1+o_{L^2}(1),\qquad X\cdot\theta=o_{L^2}(1),\qquad
 \langle\theta_a,\theta_b\rangle=\delta_{ab}-X_aX_b+o_{L^2}(1),
 \label{gramX}\\
 dX_a&=\alpha\theta_a+o_{L^2}(1),\qquad
 \nabla\theta_a=-\alpha X_a h+o_{L^2}(1).\label{derX}
\end{align}
\paragraph{Projection to the sphere.}
The vector $X$ need not have length bounded away from zero.
Translating it slightly before radial projection avoids its zeros
without sacrificing the derivative estimate.
On $A_0=\{|X|<1/2\}$ we have $|A_0|_h=o(1)$ and
$\int_{A_0}|dX|^2\dvh=o(1)$. For $|\xi|\le\rho<1/4$, the
average of $|X-\xi|^{-2}$ over the $\xi$-ball is at most $C\rho^{-2}$
by integration in dimension five. Choose $\rho\downarrow0$ slowly
enough that $C\rho^{-2}\int_{A_0}|dX|^2\dvh\to0$. The smooth
four-dimensional domain has image of five-dimensional measure zero
under $X$ (cover coordinate blocks by cubes of side tending to zero).
Hence we can choose $\xi$ outside this image so that
$x_j=(X-\xi)/|X-\xi|$ has $o(1)$ Dirichlet energy on $A_0$.
On the complement differentiate the radial projection using
\eqref{gramX}. Altogether
\[
              \|x_j-X\|_2+\|dx_j-\alpha\theta\|_2=o(1).
\]
In particular $dx_j$ is $o(1)$ in $L^2$ from fiberwise isometries
to $(\Sp,g_*)$. This is a statement about pointwise distance to the
set of linear isometries. Indeed project $\theta$ to $x_j^\perp$.
The discarded component tends to zero in $L^2$, and
\eqref{gramX} makes the four squared singular values of the projection
tend to one in $L^2$. The factor $\alpha$ in $dx_j$ cancels the
length rescaling in $g_*$. This proves the first part of
\eqref{pullback} by the chain rule,
since the round squared norm of the derivative is
$\alpha^2(\delta_{ab}-x_ax_b)F_a F_b$ for ambient partial derivatives
$F_a$ of a smooth extension.

\paragraph{The limiting measure.}
To identify it, take the divergence of the dual
of $\alpha\sum_a F_a(x_j)\theta_a$. By \eqref{gramX}--\eqref{derX}
it agrees up to $o_{L^2}(1)$ with
\[
       (\lap_*F)(x_j)
        =\alpha^2\big((\delta_{ab}-x_ax_b)F_{ab}-4x_aF_a\big)(x_j)
\]
with repeated indices summed. The $L^2$ estimate uses boundedness
of $\theta$ in the term containing $dx_j$ and the second identity
of \eqref{derX} in the term containing $\nabla\theta$.
Integration shows that every weak limit
annihilates the round Laplacian. Such a probability measure is
$d\sigma$, since each smooth mean-zero function is a Laplacian
by elliptic solvability on the sphere \cite[Theorem~16.13]{Dy}.
This proves the measure assertion and the energy convergence by
$\|\sbar_h-S\|_2\to0$. The same formulas hold for smoothly converging
sequences of test functions on $\Sp$.

\subsection{Truncation of overlapping near-minimizers}

The estimate \eqref{pullback} is in $L^1$. Multiplying it immediately
by $v_j^2$ could lose control on a small set. We isolate the
variational fact that permits this multiplication after truncation.

\begin{lemma}\label{tails}
Under the hypotheses on $v_j$ in Proposition~\ref{profile}, for
\emph{any} $H_j\to\infty$,
\[
 \int_{\{v_j>H_j\}}v_j^4\dvh\longrightarrow0,\qquad
                      \ebar_h((v_j-H_j)_+)\longrightarrow0 .
\]
\end{lemma}
\begin{proof}
Suppress $j$ and use the probability measure $d\nu=v^4\,dv_h$.
Choose a fixed $B$ so large that $B^{-2}<c/2$, where
$\int v^2\dvh\ge c$. Since $\int_{\{v>B\}}v^2\dvh\le B^{-2}$,
Cauchy--Schwarz gives $\nu\{v\le B\}\ge c^2/4$.
For $H=H_j>B$ take
\[
 F=\begin{cases}
 0 & v\le B,\\
 \log(v/B)/\log(H/B) & B<v<H,\\
 1 & v\ge H .
 \end{cases}
\]
The logarithm cancels the weight in \eqref{variance}, so
\[
 S\operatorname{Var}_{\nu}(F)
       \le\frac{3\|dv\|_2^2}{\log^2(H/B)}+o(1)=o(1).
\]
The variance is at least $\nu\{v\le B\}\,\nu\{v\ge H\}$ by the
double-integral formula for variance. This proves the first claim.
Now $\|\min(v,H)\|_4\to1$ and
\[
 \ybar\|\min(v,H)\|_4^2+\ebar_h((v-H)_+)\le \ebar_h(v)
\]
because the two gradients have disjoint supports almost everywhere
and the modified scalar cross term is nonnegative. This proves the second.
\end{proof}

\subsection{Balancing and equality}

\begin{proof}[Completion of the proof of Proposition~\ref{profile}]
Pass to a weak limit $\nu$ of $(x_j)_*(v_j^4\,dv_h)$ on $\Sp$.
This probability measure has no atoms. Indeed Lemma~\ref{tails}
implies $\lim_{H\to\infty}\limsup_j\int_{\{v_j>H\}}v_j^4\dvh=0$
by a diagonal choice. Below height $H$ the integral of a nonnegative
continuous test is bounded by $H^4$ times its integral against
$(x_j)_*dv_h$. First fix $H$, then shrink a neighborhood of a point,
and finally let $H$ increase.

For $|b|<1$ consider the round conformal transformation
\[
      T_b(x)=b+\frac{(1-|b|^2)(x+b)}{|x+b|^2}.
\]
It has inverse $T_{-b}$ and length factor $\lambda_b$, as seen by
differentiating inversion. Hence
$\int\lambda_b^4\dd\sigma=1$ and $E_*(\lambda_b)=S$ by
the unmodified version of \eqref{change}. By Hersch's balancing lemma
\cite[Corollary~5]{La}, there is $b$ with $\int T_b\dd\nu=0$.
Indeed the map $b\mapsto\int T_b\dd\nu$ extends to the identity
on the boundary of the ball, since $T_b(x)\to q$ as $b\to q\in\Sp$
except at $x=-q$. If it missed zero, radial projection would give
a retraction onto $\Sp$. This is impossible by Stokes' theorem
applied to the round volume form after uniform smooth approximation
and normalization, since the boundary restriction has degree one.

The balance is imposed on the limiting measure. The parameter
$b$ can therefore be held fixed when applying \eqref{pullback}.
Let $F_a=(T_b)_a\circ x_j$ for $1\le a\le5$ and
$\ell=\lambda_b\circ x_j$. These functions satisfy
\begin{equation}\label{balanced}
 \sum_aF_a^2=1,\qquad \int v_j^4 F_a\dvh=o(1),\qquad
 \sum_a|dF_a|^2=4\alpha^2\ell^2+r_j,\qquad \|r_j\|_1=o(1).
\end{equation}
The last equality uses \eqref{pullback} and conformality in four
dimensions. Only now, with $b$ fixed and $r_j$ known, choose $H_j\to\infty$
so slowly that
$H_j^2\|r_j\|_1\to0$. By Lemma~\ref{tails} we may replace $v_j$
by $u=\min(v_j,H_j)/\|\min(v_j,H_j)\|_4$ with $o(1)$ change in
$L^4$ and energy norm. In particular $\ebar_h(u)\to S$, the balancing
still holds, and $\int u^2|r_j|\dvh=o(1)$.

Sum \eqref{variance} for the five $F_a$. Their variances add up
to $1-o(1)$ because their squares sum to one and they are balanced.
By \eqref{balanced} and $12\alpha^2=S$ we obtain
\[
 S-o(1)\le 3\int u^2\sum_a|dF_a|^2\dvh
                 =S\int u^2\ell^2\dvh+o(1).
\]
Cauchy--Schwarz bounds the last integral by
$\|u\|_4^2\|\ell\|_4^2=1+o(1)$. Hence
\[
 \|u^2-\ell^2\|_2^2=1+\|\ell\|_4^4-2\int u^2\ell^2\dvh=o(1).
\] This proves $\|v_j-\ell\|_4\to0$.
Finally $\ebar_h(v_j),\ebar_h(\ell)\to S$ and the midpoint has $L^4$
norm tending to one. Its energy is therefore at least $S-o(1)$,
and the parallelogram identity gives $\ebar_h(v_j-\ell)\to0$.
This controls the gradients since $\sbar_h>0$, proving \eqref{classification}.
\end{proof}

\section{Almost parallel sections of the period line}\label{line}

For a smooth section of $L$ of length at most one, put
\begin{equation}\label{error}
 \err_g(e)=\|1-|e|\|_{2,g}+\|\nabla^L e\|_{2,g}.
\end{equation}
On the reference metric $h$ we want a section with $\err_h(e)=o(1)$.
The way we obtain it depends on which period we are estimating.

\subsection{The determinant section for Theorem~\ref{thm:mod}}
By the local spin representation \cite[\S4]{GL}, the two half-spin bundles have determinant $\Ld$, since each local
spin representation has determinant one and the central circle
acts by scalar multiplication. Their determinant connections
coincide with the given connection on $\Ld$. Hence
\[
                      e=\det W\in\Gamma(M,\Ld^{\otimes2}).
\]
Hadamard's inequality and \eqref{frame} give $|e|\le1$ and
$\|1-|e|\|_2=o(1)$. In the derivative of the exterior product the
four main terms sum to $\kappa\tr(\Cl(V))e=0$ in direction $V$.
This multilinear identity holds even where $W$ is singular.
The remaining terms are bounded by the error in \eqref{frame}
times a fixed constant. We have proved
\begin{equation}\label{section}
             L=\Ld^{\otimes2},\qquad e=\det W,\qquad
                          |e|\le1,\qquad \err_h(e)=o(1).
\end{equation}
This completes the construction for the index-zero estimate.
A reader interested only in that estimate can proceed to
Section~\ref{moving}.

\subsection{The spectral estimate for Theorem~\ref{uniform}}
Throughout the spectral argument $\Ld$ is flat, $\rho=0$ and
$\sbar_h=s_h$. Thus $D$ on the $\mathrm{spin}^c$ bundle has
$D^2=\nabla^*\nabla+s_h/4$. All further twisting in this section
is by the independent line $L$ with curvature $F_L=-2\pi i A$,
where $A$ is harmonic and $\|A\|_2\le B$.

In the application we start from a metric with a section of
small fixed error. We can transfer it to a test section in $h$
with a small Rayleigh quotient. The following estimate lets us
improve this fixed bound to an error tending to zero. This is what
allows us to repeat the construction at every new metric.
\begin{proposition}\label{gap}
In the even case, on a framed sequence $h$ with $\|A\|_2\le B$, let $\mu_j$ be the least
eigenvalue of $(\nabla^L)^*\nabla^L$ on sections of $L$. Every finite limit point of $\mu_j$ lies in
\[
                    \{0\}\cup[S/3,\infty).
\]
This spectral exclusion holds for any sequence of eigenvalues of
the connection Laplacian. If $\mu_j\to0$, there are smooth sections
$e$ with
\[
  |e|\le1,\qquad
  \err_h(e)=o(1).
\]
\end{proposition}

Throughout the proof of Proposition~\ref{gap} the metric is $h$.
Parentheses denote the real part of the $L^2$ inner product. We
use the four complex columns of $W$ in \eqref{frame}.
\subsection{Curvature paired with a variable weight}

A direct estimate for the twisting term in the Dirac square would
give a multiple of $\|F_L\|_2\|u\|_4^2$. We have no smallness assumption
on $\|F_L\|_2=2\pi\|A\|_2$. Instead we exploit harmonicity of $A$ and
the equation for the frame to control its integral against certain
weights.

For nonnegative functions $v=v_j$ consider the estimate
\begin{equation}\label{weight}
 \|v f\|_2\le C_v\big(\|f\|_2+\|df\|_2\big)
       \quad\text{for every real }f\in H^1(M,h),
\end{equation}
where $C_v$ is independent of $j$. In particular $\|v\|_2\le C_v$.
We will verify this estimate for the derivatives of two sections by
adding their second-order equations.

\begin{lemma}\label{avoid}
For every sequence $v$ satisfying \eqref{weight},
\[
                  \int_M |A|v\dvh=o(1).
\]
\end{lemma}
\begin{proof}
Let $E$ be any of the four complex columns of $W$. Put
$R_a=\nabla_{e_a}E-\kappa \Cl(e_a)E$ in an orthonormal tangent frame,
$U=\Cl(A)E$ and $D=\sum_a \Cl(e_a)\nabla_{e_a}$, the Dirac
operator. We use $\Cl(A)=\sum_{a<b}A_{ab}\Cl(e_a)\Cl(e_b)$. Then
\[
 DU=\Cl(dA+d^*A)E+\kappa\sum_a \Cl(e_a)\Cl(A)\Cl(e_a)E
             +\sum_a \Cl(e_a)\Cl(A)R_a
    =\sum_a \Cl(e_a)\Cl(A)R_a .
\]
Here Clifford multiplication on forms is extended using the
ordered product on increasing multi-indices. In a normal frame the
terms from differentiating $A$ give $\Cl(dA+d^*A)$ because
$\Cl(e_a)\Cl(\eta)=\Cl(e^a\wedge\eta)-\Cl(\iota_{e_a}\eta)$. This term
vanishes by harmonicity. For each basic two-form
the two indices in that form cancel the two remaining indices in
the middle sum. Consequently $\|U\|_2\le C B$ and
$\|DU\|_1\le C B\|R\|_2=o(1)$.

Choose $f=vU/|U|$ where $U\ne0$ and zero elsewhere, and solve
$D\xi=f$. Here and below we use elliptic regularity and the Fredholm
alternative on each fixed closed manifold \cite[Theorems 16.1,
16.13 and Remark 16.2]{Dy}. Since $\Phi=0$, the square formula \eqref{square} gives
$D^2=\nabla^*\nabla+s_h/4$, hence invertibility and
\[
 \|\nabla\xi\|_2^2+\tfrac14\int s_h|\xi|^2\dvh=\|f\|_2^2,
 \qquad (\ybar/6)\|\xi\|_4^2\le\|f\|_2^2 .
\]
The second inequality uses $|d|\xi||\le|\nabla\xi|$ and $s_h>0$.
Thus $\||\xi|\|_{H^1}$ is uniformly bounded.

Let $P_t$ be radial projection onto the closed ball of radius $t$ in
each fiber and put $w=\xi-P_t\xi$. For either $P_t$ or $I-P_t$ the
real differential is symmetric with eigenvalues in $[0,1]$ wherever
it exists. In particular
$\operatorname{Re}\langle\nabla\xi,\nabla w\rangle\ge|\nabla w|^2$
and $\operatorname{Re}\langle\xi,w\rangle\ge |w|^2$.
These inequalities hold almost everywhere for $H^1$ sections by
the radial chain rule, including the zero derivative of
$(|\xi|-t)_+$ on its zero set. The square formula in weak form gives
\[
 \|Dw\|_2^2\le (D\xi,Dw)
    \le \|\one_{\{|\xi|>t\}} f\|_2\|Dw\|_2 .
\]
By \eqref{weight}, the first norm on the right is at most
$t^{-1}\|v|\xi|\|_2\le C/t$. Hence
\[
 \int v|U|\dvh=(U,D\xi)=(DU,P_t\xi)+(U,Dw)
                \le t\|DU\|_1+C B/t.
\]
First let $j\to\infty$ at fixed $t$, then $t\to\infty$.

Finally put $G=W^*W-I$. Since $\nabla-\kappa \Cl(\cdot)$ is a metric
connection, \eqref{frame} gives $\|G\|_2+\|dG\|_2=o(1)$.
On $\{|G|<1/2\}$, $WW^*\ge I/2$, so $|A|$ is bounded by a constant
times $\sum_E|\Cl(A)E|$. Indeed the Clifford products $\Cl(e_a)\Cl(e_b)$,
$a<b$, are orthogonal for the Hilbert--Schmidt product with squared norm
four, by the Clifford relations and cyclicity of the trace.
On the complement,
\[
 \int_{\{|G|\ge1/2\}} |A|v\dvh
          \le 2B\|v|G|\|_2=o(1)
\]
by \eqref{weight}. This proves the lemma.
\end{proof}

Taking $v=1$ gives $\|F_L\|_1=o(1)$. Interpolation with the
uniform $L^2$ bound even gives $\|F_L\|_p=o(1)$ for $1\le p<2$.
We need the full assertion of Lemma~\ref{avoid} because the
derivatives paired with curvature below have only an $L^2$ bound
and the extra property \eqref{weight}.

\subsection{From the connection Laplacian to the Dirac operator}

\begin{proof}[Proof of Proposition~\ref{gap}]
We prove the eigenvalue assertion for any eigenvalue of
$(\nabla^L)^*\nabla^L$. Pass to a subsequence on which the eigenvalues
$\mu=\mu_j$ have a finite limit, and choose smooth eigensections $z$
with $\|z\|_2=1$. Thus $\|\nabla^Lz\|_2^2=\mu$ and $\|z\|_4$ is bounded
by \eqref{sob} applied to $|z|$. The spectral assertions on each
manifold follow from elliptic theory \cite[Chapters~16--17]{Dy}.

The idea is to turn $z$ into an approximate eigenspinor. On the
unit-volume round sphere the first positive Dirac eigenvalue is
$2\alpha$ \cite[Theorem~2.1.3]{Gi}. We will obtain the same lower bound
in the limit for the approximate eigenspinors that retain positive
$L^2$ norm. The minima of $s_h$ could tend to zero, and the line
curvature can concentrate. We adapt the proof of Friedrich's inequality
\cite[Theorem~3.1.1 and its proof]{Gi}.

Let $D_L$ be the Dirac operator on $\Sigma_h\otimes L$. For a complex
column $E$ of the frame put
\[
 \psi=E\otimes z,\qquad
 \chi=\sum_b \Cl(e_b)E\otimes\nabla^L_{e_b}z .
\]
With $R_a$ as in Lemma~\ref{avoid}, the two product rules are
\begin{align}
 D_L\psi&=-2\alpha\psi+\chi+\sum_a \Cl(e_a)R_a\otimes z,\label{first}\\
 D_L\chi&=\mu\psi+\alpha\chi+\Cl(F_L)\psi
             +\sum_{a,b}\Cl(e_a)\Cl(e_b)R_a\otimes\nabla^L_{e_b}z .
             \label{second}
\end{align}
Indeed $DE=-4\kappa E+\sum_a \Cl(e_a)R_a$. In the second line,
in a normal tangent frame, the diagonal second derivatives of $z$
give $\mu z$ and the off-diagonal commutators give $F_L(e_a,e_b)z$.
The frame derivative contributes $\alpha\chi$ because
$\sum_a \Cl(e_a)\Cl(e_b)\Cl(e_a)=2\Cl(e_b)$ and $2\kappa=\alpha$.

Choose the nonnegative root $a$ of $a(a+3\alpha)=\mu$ and set
\begin{equation}\label{eigchoice}
        \xi=\chi+a\psi,\qquad \lambda=\alpha+a .
\end{equation}
The coefficients in \eqref{first}--\eqref{second} give
$\mu-2\alpha a=\lambda a$. Hence
\begin{equation}\label{approxdirac}
 D_L\xi=\lambda\xi+r,\qquad |r|\le C\bigl(|F_L|\,|z|
                  +|R|(|z|+|\nabla^L z|)\bigr).
\end{equation}
The bound $\|\xi\|_2\le C$ is immediate. We will show that
$\|r\|_1=o(1)$ and that, if $\lim\lambda<2\alpha$, then
$\|\xi\|_2\to0$ for every column.

\subsection{A bounded test for an equation with an integrable error}

The error in \eqref{approxdirac} can only be paired directly with
bounded tests. We construct such a test by solving a second-order
equation and then truncating its Dirac derivative.

On twisted spinors put $H=\nabla^*\nabla+s_h/4$. The square formula
is $D_L^2=H+\Cl(F_L)$ \cite[Proposition~58.2]{Wa}. The scalar Yamabe
inequality and $|d|u||\le|\nabla u|$ give
\[
            (Hu,u)\ge (\ybar/6)\|u\|_4^2 .
\]
Here we used $s_h>0$. We can therefore solve
\begin{equation}\label{aux}
          H\eta=\xi,\qquad q=D_L\eta,\qquad
                    D_Lq=\xi+\Cl(F_L)\eta .
\end{equation}
Testing with $\eta$ bounds $\|\eta\|_4+\|\nabla\eta\|_2$ uniformly.

\paragraph{One estimate for both sections.}
Put $U=|z|^2+|\eta|^2$. The two equations give
\begin{align*}
 -\tfrac12\lap U+|\nabla^L z|^2+|\nabla\eta|^2+\tfrac14s_h|\eta|^2
   &=\mu |z|^2+\Re\langle\xi,\eta\rangle\\
   &\le \tfrac12|\nabla^L z|^2+C U ,
\end{align*}
since $|\xi|\le C(|\nabla^Lz|+|z|)$. Thus $-\lap U\le C U$ and
$\|U\|_2\le C$. For $p=2,4,8,\ldots$, testing by $U^{p-1}$ gives
\[
  \frac{4(p-1)}{p^2}\|d(U^{p/2})\|_2^2\le C\|U\|_p^p .
\]
By \eqref{sob}, $\|U\|_{2p}\le(C'p)^{1/p}\|U\|_p$. The product of
these factors converges, so $\|U\|_\infty\le C$. Testing the
inequality with both gradient terms retained against $f^2$ now gives
\begin{equation}\label{linfty}
 \|z\|_\infty+\|\eta\|_\infty\le C,\qquad
 \|f\nabla^L z\|_2+\|f\nabla\eta\|_2
                   \le C(\|df\|_2+\|f\|_2).
\end{equation}
Indeed the term from integration by parts is bounded by
$\int |f||df||dU|\dvh$, and $|dU|\le C(|\nabla^Lz|+|\nabla\eta|)$,
so one absorbs half the gradient terms. Density gives the estimate
for every real $f\in H^1$.

In particular $|\xi|$ and $|q|$ satisfy \eqref{weight}.
Lemma~\ref{avoid}, \eqref{approxdirac} and \eqref{aux} give
\begin{equation}\label{mixed}
 \int |F_L|(1+|\xi|+|q|)\dvh=o(1),\qquad
              \|r\|_1=o(1),\qquad \|D_Lq\|_2\le C .
\end{equation}
The last estimate uses $\|F_L\|_2\le 2\pi B$. The term
$\Cl(F_L)\eta$ need not be small in $L^2$.

\paragraph{The constant in the estimate.}
By \eqref{aux} and \eqref{mixed},
\[
 \|q\|_2^2=(\xi,\eta)+o(1)
  =\|\nabla\eta\|_2^2+\tfrac S4\|\eta\|_2^2+o(1).
\]
The scalar error is at most $\tfrac14\|s_h-S\|_2\|\eta\|_4^2$.
The pointwise inequality $|D_L\eta|^2\le4|\nabla\eta|^2$ therefore
gives $(3/4)\|q\|_2^2\ge(S/4)\|\eta\|_2^2-o(1)$. As
$S/3=4\alpha^2$, Cauchy--Schwarz in the first equality yields
\begin{equation}\label{friedrich}
               2\alpha\|q\|_2\le\|\xi\|_2+o(1).
\end{equation}
Indeed $\|\eta\|_2\le\|q\|_2/(2\alpha)+o(1)$, and the conclusion
follows on taking limits of the bounded norms, including when
$\|q\|_2\to0$.

\paragraph{Truncation.}
We claim that
\begin{equation}\label{specialtest}
             \|\xi\|_2^2\le\lambda\|\xi\|_2\|q\|_2+o(1).
\end{equation}
By \eqref{aux} and \eqref{mixed}, $(\xi,D_Lq)=\|\xi\|_2^2+o(1)$.
To test \eqref{approxdirac} put $q_t=P_tq$ for $t\ge1$, using the
radial projection of Lemma~\ref{avoid}. Its differential inequality
and the twisted square formula give
\begin{align*}
 \|\nabla q_t\|_2^2
 &\le (D_Lq,D_Lq_t)-(\Cl(F_L)q,q_t)\\
 &\le 2\|D_Lq\|_2\|\nabla q_t\|_2
                         +Ct\int |F_L||q|\dvh .
\end{align*}
Thus for every fixed $t$, $\limsup_j\|\nabla q_t\|_2\le C$ with
$C$ independent of $t$. Since $|q_t|=t$ where $|q|>t$, applying
\eqref{weight} with $v=|\xi|$ and $f=|q_t|$ gives
\[
 \limsup_j\|\one_{\{|q|>t\}}\xi\|_2\le C/t,\qquad
 \limsup_j|(\xi,D_L(q-q_t))|\le C/t .
\]
The second bound follows from the first because the derivative of
$q-q_t$ vanishes almost everywhere on $\{|q|\le t\}$ and
$\|D_L q_t\|_2\le2\|\nabla q_t\|_2$. Finally,
\[
 (\xi,D_Lq_t)=(D_L\xi,q_t)
          \le\lambda\|\xi\|_2\|q\|_2+t\|r\|_1 .
\]
Taking $j\to\infty$ first and then $t\to\infty$ proves
\eqref{specialtest}.

\subsection{Excluding the open interval}

Suppose $0<\lim\mu<S/3$. Since $\alpha(\alpha+3\alpha)=S/3$,
\eqref{eigchoice} gives $\lim\lambda<2\alpha$.
Equations \eqref{friedrich} and \eqref{specialtest} force
$\|\xi\|_2\to0$ for each of the four columns.

To see the contradiction, work in a local unitary frame of $L$.
The endomorphism $P=\Cl(\nabla^Lz)+azI$ has
\[
      |P|_{\HSnorm}^2=4\bigl(|\nabla^L z|^2+a^2|z|^2\bigr).
\]
Indeed each $\Cl(e_b)$ is traceless and these four matrices are
orthogonal for the complex Hilbert--Schmidt product. On
$\{|W^*W-I|<1/2\}$ we have $WW^*\ge I/2$, so
$\sum_E|\xi_E|^2=|PW|_{\HSnorm}^2\ge |P|_{\HSnorm}^2/2$.
This set has volume tending to one and carries $1-o(1)$ of
the squared norm of $z$ by \eqref{linfty}. Since $\lim a>0$,
the sum cannot tend to zero. This proves the gap.

If $\mu\to0$, \eqref{sob} for $|z|$ and $\|z\|_2=1$ imply
$\|z\|_4\to1$ and $\||z|^2-1\|_2\to0$. Radial projection to the
unit disk decreases the covariant energy. Its smooth equivariant
approximations $z/(1+|z|^{2k})^{1/(2k)}$ also have differential
norm at most one and converge uniformly on bounded sets to that
projection. Indeed at radius $r$ the two stretches are
$(1+r^{2k})^{-1/(2k)}$ in the angular direction and
$(1+r^{2k})^{-1-1/(2k)}$ in the radial direction. Choosing $k\to\infty$
gives the required sections.
\end{proof}

\begin{remark}
The same gap can be expressed using the first eigenvalue $\Lambda_j$
of $6(\nabla^L)^*\nabla^L+s_h$. If either $\Lambda_j$ or $\mu_j$
is bounded above, then
\[
                    \Lambda_j=S+6\mu_j+o(1).
\]
Indeed in either case $\mu_j$ is bounded by positivity of $s_h$ or
by assumption. Its normalized first eigensection has bounded $L^4$
norm by \eqref{sob} applied to its length, so testing gives the upper
bound. The normalized minimizer for $\Lambda_j$ now has bounded
Dirichlet energy and hence bounded $L^4$ norm as well. Its scalar
term is $S+o(1)$ by H\"older's inequality, proving the reverse bound.
Thus a sufficiently small fixed upper bound on $\Lambda_j-S$ forces
$\Lambda_j\to S$.
\end{remark}

\subsection{Moving a section between metrics}\label{moving}

Return to the common setting of both theorems. Here are two consequences of a single cutoff. Write $h=u^2g$,
assume $\ebar_g(u)\le S+1$, and let $|e|\le1$. For $D,R>1$ put
$\tilde e=\chi(u)e$ with $\chi=1$ below $D$, zero above $DR$
and linear in $\log u$ between them. Then
\begin{equation}\label{cutline}
 \|\nabla^L\tilde e\|_{2,h}
       \le DR\,\err_g(e)+\frac{\|du\|_{2,g}}{\log R},
 \qquad
 \|1-|e|\|_{L^2(\{u\le D\},h)}\le D^2\err_g(e).
\end{equation}
Indeed the gradient norm in $h$ has weight $u^2$ in the squared
integral, and the volume weight is $u^4$. Also
$6\|du\|_{2,g}^2\le \ebar_g(u)$. For smooth sections one can instead use
$\chi(u)=\psi(\log(u/D)/\log R)$ with $0\le\psi\le1$ smooth,
one on $(-\infty,0]$, zero on $[1,\infty)$ and $|\psi'|\le2$.
This costs at most a factor two on the derivative term.

First, in the even case, suppose $h$ is the reference metric in
Proposition~\ref{prop:frame}. Since $J(g,h)\ge c_0$,
\[
 \int_{\{u\le D\}}u^2\dg\ge c_0-D^{-2},\qquad
 \vol_h\{u\le D\}\ge(c_0-D^{-2})^2
\]
for $D^{-2}<c_0$. Fix $D$ with $D^{-2}<c_0/2$.
Then $\|\tilde e\|_{2,h}\ge c_0/2-D^2\err_g(e)$.
Choose $R$ large and then a fixed $\eps_0>0$ small. If
$\err_g(e)\le\eps_0$, \eqref{cutline} makes the connection Rayleigh
quotient in $h$ less than $S/6$. Proposition~\ref{gap}
gives sections of error $o(1)$ in $h$.

Second, suppose $\err_g(e)=o(1)$ and $u$ is $o(1)$ in $L^4(g)$
from a function bounded above by a fixed constant. Take $D$ strictly
larger than this bound. If the comparison function is $v\le D_0$ with $0<D_0<D$,
then $(1-D_0/D)u\le|u-v|$ on $\{u>D\}$. Thus
$\vol_h\{u>D\}=o(1)$, so
\eqref{cutline} with $R\to\infty$ slowly gives
$\err_h(\tilde e)=o(1)$ and $\|\tilde e-e\|_{2,h}=o(1)$.
The latter conclusion will let us compare the original labels.

\section{Construction of the labeled metrics}\label{charts}

We now prove Proposition~\ref{analytic}. A vertex will be required
to have small scalar error, large average spinor length and a
section of small error. The tolerances require some care. Starting
from a vertex, we will construct many other metrics realizing given
hyperbolic parameters. Each of them must again be a vertex, so that
the same construction can start there.

\subsection{One collection of metrics at each index}\label{choice}

Fix $R>3$ as in Proposition~\ref{analytic}.
First apply the estimates of Proposition~\ref{prop:frame} and
Section~\ref{moving} at their fixed tolerances $\eta_0,\eps_0$.
For Theorem~\ref{thm:mod} any fixed $\eps_0>0$ works since
\eqref{section} requires no input section.
We will use the errors in the resulting estimates to choose the
smaller tolerance for membership in $\mathcal V_j$.

An initial pair consists of a unit-volume metric $g$ with $\sbar_g>0$ and a smooth section $e_g$ satisfying
\[
 \|\sbar_g-S\|_2\le\eta_0,\qquad I(g)\ge1-10^{-4},\qquad
                  |e_g|\le1,\qquad \err_g(e_g)\le\eps_0 .
\]
For each initial pair use Proposition~\ref{prop:frame} to choose
a reference $h$ with frame. In the index-zero case take its
determinant section \eqref{section}. In the even case use the first
transfer of Section~\ref{moving}. This gives $\err_h(e)=o(1)$
in either case. Put $R_0=K_0^{-1}(c_0)$, decreasing $c_0$ to lie in $(0,1)$ if necessary, so $d(g,h)\le R_0$.
Let $x_h$ be the map of Proposition~\ref{profile}. By
\eqref{pullback} and the round energy identity, every
$p\in\overline B_{\HS}(o,R_0+2R)$ gives a test $\ell_p\circ x_h$
of norm $1+o(1)$ in $L^4$ and energy $S+o(1)$.
Normalize and correct by \eqref{correct} to get $h[p]=u_p^2h$.
Then
\begin{equation}\label{realize}
 \begin{split}
 \|u_p-\ell_p\circ x_h\|_{4,h}&=o(1),\qquad
                 \|\sbar_{h[p]}-S\|_{2,h[p]}=o(1),\\
 I(h[p])&=1-o(1),\qquad \err_{h[p]}(e_{h[p]})=o(1)
 \end{split}
\end{equation}
for appropriate smooth labels of length at most one. The last line
uses $I(h)\to1$, \eqref{adj} and the second transfer in
Section~\ref{moving}. Indeed the profiles are bounded above and below
on the fixed parameter ball, and $u_p^4$ differs from their fourth
powers by $o(1)$ in $L^1(h)$. We can use $h[o]=h$.

We spell out the uniformity here. The errors of the references,
including the frame errors, $1-I(h)$ and the line errors, can be
made uniformly small over the initial pairs. Choose within $1/j$ of
the infimum of their sum subject to $J(g,h)\ge c_0$ and the stated
pointwise bounds. If the infima failed to tend to zero uniformly we could choose
one offending initial pair along a subsequence, contradicting Proposition~\ref{prop:frame} and the preceding construction.
Use the construction of the maps in Section~\ref{profiles} with the
translation radius tending to zero slowly in the uniform error.
The estimates for fixed smooth functions then hold uniformly by the
same sequential argument. For varying $p$ in the compact ball, pass
to a convergent subsequence of parameters, on which the profiles
converge smoothly. This proves uniformity also in \eqref{realize}.

Let $a_j\to0$ bound all these scalar and section errors and all
deficits $1-I$ of the references and realizations. At an index
without initial pairs take $a_j=0$. Set
\begin{equation}\label{tol}
 d_j=S-\ybar_j+j^{-1},\qquad
             \epsilon_j=(a_j+d_j^{1/4})^{1/2}.
\end{equation}
The extra room $d_j^{1/4}=o(\epsilon_j)$ will accommodate the small
bubbles. Define $\mathcal V_j$ to consist of all pairs of a metric
$g$ of volume one and $\sbar_g>0$ and a smooth
section $e_g$ satisfying
\begin{equation}\label{vertices}
 \|\sbar_g-S\|_{2,g}\le\epsilon_j,\qquad I(g)\ge1-10^{-4},\qquad
              |e_g|\le1,\qquad \err_g(e_g)\le\epsilon_j .
\end{equation}
For all large $j$ every vertex is initial, and all the references and
realizations belong to $\mathcal V_j$. This is the reason for choosing
$\epsilon_j$ last. There is no accumulation of error in passing
from one vertex to the next.

\subsection{A common chart for all neighboring vertices}

Fix $g\in\mathcal V_j$. To prove \eqref{chart}--\eqref{step}
we must represent the entire $d$-neighborhood of $g$ in one copy
of $\HS$. Use the single reference metric $h$ chosen for $g$.
Write $g=v^2h$. The vertex condition gives $\ebar_h(v)=\int \sbar_g\dg\to S$
and $\int v^2\dvh\ge c_0$. By Proposition~\ref{profile} there is
$p_g$ with
\[
 \|v-\ell_{p_g}\circ x_h\|_{4,h}=o(1),\qquad
                    d_{\HS}(o,p_g)\le R_0+o(1).
\]
One can choose a best approximation on the closed ball of radius
$R_0+1$. Indeed any contrary sequence has a subsequence satisfying
\eqref{classification}, and \eqref{overlap} bounds the limiting
radius by $R_0$.

For $z=u_z^2h$ with $d(g,z)\le R$ we have
\[
 K_0(R)\le\int v^2u_z^2\dvh
                     \le C(R_0)\int u_z^2\dvh+o(1).
\]
The same argument now gives parameters $p_z$ in a fixed compact ball
for all these vertices, with
\begin{equation}\label{uniformprofile}
       \|u_z-v_z\|_{4,h}=o(1),\qquad
       v_z=\ell_{p_z}\circ x_h,\qquad 0<c_R\le v_z\le C_R .
\end{equation}
Thus $d(z,z')=d_{\HS}(p_z,p_{z'})+o(1)$ by \eqref{overlap}.
All the overlaps here stay uniformly positive, so inversion of $K_0$
is uniform. If $d(z,z')\le1$ with only $z$ known to be in the chart,
use the same estimate with $u_z$ in place of $v$. It gives a positive
lower bound for $J(h,z')$, hence a profile also for $z'$.
The hyperbolic triangle inequality proves \eqref{step}.

Postcompose $z\mapsto p_z$ by an isometry sending $p_g$ to $o$.
This gives \eqref{chart}. Before postcomposition, any parameter
within $R-1$ of $p_g$ lies in the realization ball. By
\eqref{realize} its realization has $d$-distance at most $R$ from
$g$, and its chosen parameter is $o(1)$ from the prescribed one,
since the two round profiles have overlap tending to one.
This gives \eqref{dense}.

\subsection{Comparison of three sections}

We next prove \eqref{triple} and the lower bound for
$|\mathcal Z|$ in Proposition~\ref{analytic}(2).
Given three vertices at pairwise $d$-distance at most $R$, use the
reference $h$ of the first vertex and \eqref{uniformprofile} for
all three. In this paragraph $z$ denotes any of the three vertices. The reverse change $h=u_z^{-2}z$ satisfies
\[
 \|u_z^{-1}-v_z^{-1}\|_{4,z}=\|1-u_z/v_z\|_{4,h}=o(1),\qquad
                \ebar_z(u_z^{-1})=\int \sbar_h\dvh .
\]
The second transfer in Section~\ref{moving} therefore supplies
sections $\tilde e_z$ of error $o(1)$ in $h$ and
$\|\tilde e_z-e_z\|_{2,h}=o(1)$. The bounded complex functions
$\langle\tilde e_z,\tilde e_{z'}\rangle$ have gradient $o(1)$ in
$L^2(h)$ by the product rule. By \eqref{variance} with $u=1$,
they differ from constants $c_{zz'}$ by $o(1)$ in $L^2(h)$.
The original pairings have the same approximations.

In a complex line the modulus of a pairing is the product of the
lengths, and the cyclic product of three pairings is the product of
the three squared lengths. Thus $|c_{zz'}|=1+o(1)$ and the cyclic
product of the constants is $1+o(1)$. Finally the weight
$u_z^2u_{z'}^2$ differs from the bounded $v_z^2v_{z'}^2$ by
$o(1)$ in $L^1(h)$. It follows that
\[
              \mathcal Z(z,z')=c_{zz'}J(z,z')+o(1).
\]
Since $J(z,z')\ge K_0(R)>0$, this proves both assertions.
In particular $a(z,g)=\overline{a(g,z)}$ and $a(g,g)=1$.

\subsection{Metrics concentrating at a prescribed point}
\label{bubbles}

We finally verify Proposition~\ref{analytic}(3). Here the order of
choices is important. The vertex tolerances in \eqref{tol} have
already been fixed. We can make the concentration scale depend on
the geometry at the current index, but the estimates after scalar
correction must still fit these tolerances.

Fix a sufficiently large $j$ and choose a smooth background metric
$g_0$ of volume one with $\sbar_{g_0}>0$ in the class.
Choose a normal radius $r_j$ for $g_0$ small enough that in all these
balls the metric is uniformly comparable with the Euclidean metric,
say within a factor two. For a unit vector $v\in L_p$ parallel
transport it radially from $p$ and cut the section off smoothly
between radii $r_j/2$ and $r_j$. The resulting $e_{p,v}$ depends
smoothly on the center and linearly on the vector. We can arrange
\begin{equation}\label{radial}
       |e_{p,v}|\le1,\qquad \|\nabla^L e_{p,v}\|_{4,g_0}\le C
\end{equation}
with $C$ independent of $j$. Indeed after reducing $r_j$ the radial
connection forms are bounded by $1/r_j$ in these frames, by smooth
dependence on the radial segments on the individual compact manifold.
The cutoff costs $C/r_j$ on volume at most $Cr_j^4$. Thus the $L^4$ bound survives any further reduction of the radius.

For $0<\xi\ll r_j$ let $u=u_{\xi,p}$ be the positive $L^4(g_0)$
normalization of the usual spherical test \cite[proof of Theorem~2.9]{Vi}
\begin{equation}\label{bubble}
       \chi(r)\frac{2\xi}{\alpha(\xi^2+r^2)}+\xi^2,\qquad
       r=d_{g_0}(p,\cdot),
\end{equation}
where $\chi$ is smooth, takes values in $[0,1]$, equals one near zero
and is supported inside $r_j/2$.
As $\xi\downarrow0$ on this fixed manifold, uniformly in $p$,
\[
 \ebar_{g_0}(u)\to S,\qquad u^4\,dv_{g_0}\ \text{concentrates at }p,
                         \qquad \|u\|_{2,g_0}\to0 .
\]
In normal coordinates rescaled by $\xi$, the limiting conformal
factor is $2/(\alpha(1+|x|^2))$, the stereographic expression for
$g_*$. The unnormalized fourth-power integral thus tends to one.
Outside radius $B\xi$ the fourth-power and gradient-square tails
are bounded by $CB^{-4}$ and $CB^{-2}$, respectively, plus errors
tending to zero for fixed $B$, by integrating $\xi^4 r^{-8}$ and
$\xi^2 r^{-6}$ against $r^3dr$. The squared $L^2$ norm is
$O_{g_0}(\xi^2(1+|\log\xi|))$, which also handles the scalar term.

Consequently, for a sufficiently small common $\xi$ at index $j$,
\begin{align}
 \ebar_{g_0}(u)&\le S+1/j,\qquad I(u^2g_0)\ge1-1/j,\notag\\
 \|u^2(1-|e_{p,v}|)\|_{2,g_0}
          &+\|u\,\nabla^L e_{p,v}\|_{2,g_0}\le1/j .\label{input}
\end{align}
The assertion about $I$ uses \eqref{adj} and the uniform extension
$\mathfrak w_x^-(z)\to1$ at the diagonal from \eqref{leading}. Here $I$ is
given by the same volume integral even though the preliminary test
metric may have modified scalar curvature of either sign. In fact, on the
region $\mathcal U$ outside the support of $\chi$ the normalized $u$ is
a constant $c_\xi\to0$. There
\[
 \int_{\mathcal U} |\sbar_{u^2g_0}-S|^2\,dv_{u^2g_0}
   =\int_{\mathcal U} |\sbar_{g_0}-Sc_\xi^2|^2\,dv_{g_0}.
\]
This explains why scalar correction is needed even for bubbles with
energy tending to $S$. For the last estimate
use that $|e_{p,v}|=1$ near $p$ and its derivative is bounded at
this fixed index.

Correct $u$ by \eqref{correct}, writing $g_p=b^2g_0$.
The bounds in that construction, with $d_j$ from \eqref{tol}, give
\begin{equation}\label{bubbleerror}
 \|u^2-b^2\|_{2,g_0}+\|\sbar_{g_p}-S\|_{2,g_p}\le C d_j^{1/2},\qquad
                         \|u-b\|_{4,g_0}\le C d_j^{1/4}.
\end{equation}
Indeed $\ybar_j\le\lambda\le S+1/j$ and
$\int u^2b^2\,dv_{g_0}\ge \ybar_j/\lambda$. The volume densities
change by $O(d_j^{1/2})$ in $L^1$, so $I(g_p)=1-o(1)$ uniformly.
Replacing $u$ by $b$ in the two section terms of \eqref{input}
costs at most
\[
      \|u^2-b^2\|_{2,g_0}
           +\|u-b\|_{4,g_0}\|\nabla^L e_{p,v}\|_{4,g_0}
                   \le C d_j^{1/4}.
\]
The bound \eqref{radial} makes this independent of the background
geometry. Since $d_j^{1/4}=o(\epsilon_j)$, all pairs $(g_p,e_{p,v})$
belong to $\mathcal V_j$ for sufficiently large $j$.

The preliminary tests vary smoothly with $p$, since near the
center they depend smoothly on squared distance and the cutoff
is constant. The corrected factor therefore depends continuously
on $p$ in the smooth topology by the simplicity argument following
\eqref{correct}. Radial transport and the cutoff give
the stated dependence of $e_{p,v}$ on $(p,v)$. This finishes the
proof of Proposition~\ref{analytic}.
\hfill$\square$

\section{The estimate independent of subdivision}\label{filling}

We now prove Proposition~\ref{control}. No spinors enter this
part of the argument. First we replace the labels by a separated
set to give the graph bounded degree. We then pass to a cover
and prove two estimates there. One controls the value of a
cocycle on a filling in terms of the length of the boundary.
The other replaces three sides of a triangle by chains whose sum
has bounded length, even for distant corners.
\subsection{A real cocycle on small triangles}

The phases in \eqref{phase} have modulus one, and \eqref{triple}
implies that the function $\Omega$ of \eqref{cocycle} has supremum norm
$o(1)$ on triples with all $d$-distances at most $R$.
For all large indices this is alternating, zero on repetitions and
uniformly smaller than $1/4$ in absolute value. For four vertices
at pairwise $d$-distance at most $R$, the expression
\[
     \Omega(y,z,t)-\Omega(x,z,t)+\Omega(x,y,t)-\Omega(x,y,z)
\]
is an integer, since all edge factors cancel after exponentiation.
Its absolute value is less than one, so it vanishes. This is precisely
the real cocycle identity.

Write $\varepsilon_\Omega$ for the supremum of $|\Omega|$ on
these triples, so $\varepsilon_\Omega=o(1)$.

\subsection{A graph of bounded degree}
Take $\sigma_0=10^{12}$, $R\ge100\sigma_0$ and
$\eta=(10^5R)^{-1}$. The large fixed radius serves only to apply
the local-to-global theorem below. Take $j$ so large that
\eqref{chart}--\eqref{step} have errors below $\eta/100$.
Choose a maximal subset of $\mathcal V_j$ with mutual
$d$-distances at least $\eta/3$. Send each vertex $x$ to a chosen
point $\bar x$ in this subset with $d(x,\bar x)<\eta/3$, fixing
the subset. Maximality suffices for this choice.
Join its distinct points by unit edges when $d\le1$.

If $d(x,y)\le1/2$, all four of $x,y,\bar x,\bar y$ lie in the
chart at $x$, by \eqref{step}. In that chart $x,\bar x$ and
$y,\bar y$ are at distance below $\eta/2$ in each pair. Thus
$d(\bar x,\bar y)<1$. The six points obtained from any labeled
triangle in Proposition~\ref{control} are likewise pairwise
within $R$. Replacing all labels by their chosen points preserves
the sum of $\Omega$. Indeed order the vertices of the subdivision
and triangulate each prism between the two labeled triangles
using this order \cite[proof of Theorem~2.10]{Ha}. The cocycle
identity applied to its three tetrahedra gives the difference of
the two triangle values as a sum on the side faces. These cancel
on the cycle. Repetitions contribute zero.

Take the connected component containing the new labels and attach
a triangle to each triple of mutually adjacent vertices, obtaining
$K_2$. Its graph has bounded degree uniformly in $j$. In the
chart at any vertex its neighbors have images in $B(o,2)$, with
mutual distances greater than $\eta/4$ by \eqref{chart}, so the
bound follows by packing. The density estimate remains available
on $B(o,R-3)$ with error $2\eta$ using points of the separated
set. Indeed choose an original label by \eqref{dense}, then its
chosen point. It stays in the chart by \eqref{step} and \eqref{chart}
bounds the movement. Such points belong to the component whenever
they are joined to its vertices by the paths constructed below.

A graph path of at most $20\sigma_0$ edges from $g$ stays in the
chart at $g$, by \eqref{step}. Consecutive images have hyperbolic
distance at most $1+\eta$. For vertices in the graph ball of radius
$4\sigma_0$ about $g$, their graph distance differs from the distance
of their images by at most three. Indeed a shortest path of length
at most $8\sigma_0$ stays in the chart, giving one bound. For the
other, subdivide the segment between the images into lengths at most
$1-5\eta$, using the least possible number of pieces. The segment
lies within $R-3$ of $o$ by the bounds on its starting point and
length. Round interior division points within $2\eta$ by
the density just proved, keeping the endpoints. Equation~\eqref{chart} gives
a graph path. Its length exceeds the hyperbolic distance by at most
two, since the segment has length below $10\sigma_0$. If the
images coincide the original vertices agree or are adjacent.

Every edge loop of length at most $12\sigma_0$ contracts by triangle
moves in $K_2$. Work in the chart of its first vertex. Insert an
approximate midpoint on every edge by the same density. This is a
triangle move, and the new edges have image length below $0.51$.
Join successive images by segments and cone this polygon to $o$,
within $B(o,R-3)$. Subdivide the parameter disk until each small
triangle has image diameter below $1/4$, and round its new vertices
within $2\eta$ to chart images. This gives a simplicial disk by
\eqref{chart}. On each prescribed boundary segment the rounded
subdivision vertices and both endpoints are pairwise adjacent or
equal, so its subdivision can be undone by triangle moves. This
accounts also for original edges exactly at the threshold.

\subsection{Passing to the cover}

We describe the graph of the universal cover of $K_2$.
Fix a base vertex. The vertices of $X$ are finite
edge paths from it, modulo backtracking and triangle moves with fixed
endpoints. Appending an edge defines the lifted edges. Projection to
the endpoint gives a graph covering in which every triangle lifts
to a closed triangle. Filling these lifts gives a covering of
$K_2$ by the bijection on vertex stars. An edge loop in the cover
projects to a word trivial by triangle moves and backtracking, and
every such move lifts. This is the universal cover. Denote the lifted graph distance by
$D_X$. The deck group $\Deck$ consists of the based loop classes
acting by concatenation at the beginning of a path. This action
is free and transitive on each fiber. Indeed two paths to the
same endpoint differ by the class of the first followed by the
reverse of the second.

Projection preserves distances between vertices in every ball of
radius $\sigma_0+2$ about a lifted vertex. Indeed project paths to
the center of length at most $\sigma_0+2$ and close them by a
shortest path between the projected endpoints. The resulting loop
has length at most $4(\sigma_0+2)$ and contracts by the preceding
paragraph. The closing path therefore lifts to the prescribed
endpoint. Projection cannot increase length, so the distances agree.
In particular the projection is injective on such a ball.
Every nonidentity element of $\Deck$ therefore moves each vertex
by more than $\sigma_0$.

We use the following result of Coulon, Hull and Kent
\cite[Definitions~2.8--2.9 and Theorem~2.10]{CHK}. In the four-point
convention a $\delta_0$-hyperbolic space satisfies
\begin{equation}\label{four}
 d_X(x,z)+d_X(y,t)\le
 \max\{d_X(x,y)+d_X(z,t),d_X(x,t)+d_X(y,z)\}+2\delta_0 .
\end{equation}
If a length space has $\delta_0$-hyperbolic balls of radius
$\sigma_0>10^7\delta_0$ with the restricted ambient distance,
and every based loop is homotopic to a finite product of loops
each freely homotopic to one of diameter at most $10^{-5}\sigma_0$,
then the space is $300\delta_0$-hyperbolic.

Here are the checks for the unit-edge length space of the covering
graph. Hyperbolic space itself satisfies \eqref{four} with constant
four. For instance, in upper half-space put
$T_{ij}=|x_i-x_j|+y_i+y_j$ for points $(x_i,y_i)$ with $y_i>0$.
The identity
\[
 2\sqrt{y_i y_j}\cosh(d_{ij}/2)
           =\sqrt{|x_i-x_j|^2+(y_i+y_j)^2}
\]
follows by inserting
$( (1+|x|^2+y^2)/(2y),\,x/y,\,(|x|^2+y^2-1)/(2y))$
in the hyperboloid. Hence $e^{d_{ij}/2}$ lies between
$T_{ij}/(2\sqrt{2y_i y_j})$ and $T_{ij}/\sqrt{y_i y_j}$.
The triangle inequality for $T$ gives
\[
 T_{12}T_{34}\le4\max(T_{13}T_{24},T_{14}T_{23}).
\]
Indeed if $T_{13}$ is the smallest cross term, bound $T_{12}$
by $2T_{23}$ and $T_{34}$ by $2T_{14}$, and relabel for the other
cases. Taking logarithms gives the claim since $\log32<4$.

Moving an arbitrary center and points of its $\sigma_0$-ball to
vertices within one, the two graph comparisons give a map into
$\HS$ with distance error at most five. Thus $\delta_0=100$ is
more than sufficient in \eqref{four}. This leaves strict slack in the
Gromov product version of the local hypothesis in \cite{CHK}.
Every lifted edge loop is a
product up to homotopy of conjugates of triangular loops by the path
description of the cover. Such triangles have diameter at most $3/2$.
For a continuous loop, divide
it by uniform continuity into finitely many arcs of diameter less
than $1/10$. Each can be straightened within a ball of radius $1/4$,
which is a tree. The resulting finite path reduces to an edge loop
after removing partial backtracks and, if needed, changing basepoint
along an edge. This proves the loop hypothesis. We conclude that the
covering graph is $\Delta_0$-hyperbolic for $\Delta_0=30000$.
In particular \eqref{four} holds with distance $D_X$ and constant
$\Delta_0$.

\subsection{Filling finite cycles in a Rips complex}\label{rips}

From now on $m=2\Delta_0+1$. Let $P$ be the Rips complex of $X$ at scale
$2m$, so every finite set of vertices of graph diameter at most
$2m$ spans a simplex. The projection of any two such vertices has
$d$-distance at most $R$ by \eqref{step} along a shortest path.
Thus $\Omega$ pulls back to a $\Deck$-invariant real cocycle on $P$,
still denoted by $\Omega$, with $\|\Omega\|_\infty=o(1)$. If a projection
identifies vertices the corresponding alternating cochain is
understood to be zero.

All chains below are finite real simplicial chains. Their
$\ell^1$ norm is the sum of the absolute values of the coefficients,
using one orientation of each simplex. Every finite
two-cycle in $P$ bounds. This is the usual contraction of a Rips
complex, for which a finite version suffices. Compare the group case
in \cite[Theorem~5]{MS}. We include the proof to specify the scale and the finite chains used here. Restrict attention to the finite support of
the cycle. Choose an origin $o$ and
a farthest vertex $x$ at distance $r>m$. Move $x$ to $x'$ at distance
$m$ towards $o$ on a geodesic. For any vertex $z$ in a simplex with
$x$, \eqref{four} gives
\[
 D_X(x',z)+r\le\max\{r-m+2m,m+r\}+2\Delta_0<r+2m .
\]
The union of each old simplex and its new image is a simplex.
The usual prism between these two simplicial maps provides a finite
chain homotopy, obtained by triangulating each simplex times the unit
interval \cite[proof of Theorem~2.10]{Ha}. The sum of distances
of the distinct image vertices to $o$
strictly decreases at every move. Once all vertices are within $m$,
cone to $o$. In particular a cocycle has the same value on any two
fillings of a given graph cycle.

\begin{lemma}\label{fill}
Each finite one-cycle $b$ of graph edges of $X$ is the boundary of
a two-chain in $P$ of norm at most $4m\|b\|_1$.
\end{lemma}
\begin{proof}
Orient each edge of the support with positive coefficient. At every
vertex total incoming weight equals total outgoing weight. Follow
positive edges to a directed cycle, subtract the minimum weight along
it, and repeat. Each step removes an edge and preserves the sum of
the weighted lengths including the cycles already removed.
It suffices to handle one closed edge walk of length $n$.

A walk of length at most $2m$ can be coned in $P$ using at most $n$
triangles. Otherwise some cyclic subpath of length $2m$ has a shorter
replacement. Indeed if all such subpaths were geodesic, repeat the
walk indefinitely, marking vertices $x_0,x_1,\ldots$ at intervals of
$m$ edges. Write $d_i=D_X(x_0,x_i)$. We have $d_0=0$, $d_1=m$ and
for $i\ge2$, by \eqref{four},
\[
      d_{i-1}+2m\le\max\{d_{i-2}+m,d_i+m\}+2\Delta_0 .
\]
Inductively $d_i\ge d_{i-1}+m-2\Delta_0>d_{i-1}$, contradicting
periodicity. Replace the subpath by a shortest path. The difference
is a loop of length at most $4m-1$, hence of vertex diameter at most
$2m$, and can be coned with fewer than $4m$ triangles. The new walk
has length at most $n-1$. Induction gives the claim.
\end{proof}

For such a cycle $b$ define $L_\Omega(b)$ to be the value of $\Omega$ on any
filling. It is well defined by the finite contraction, linear and
$\Deck$-invariant. We have
\begin{equation}\label{boundedL}
                  |L_\Omega(b)|\le4m\|\Omega\|_\infty\|b\|_1 .
\end{equation}

For the boundary of a lifted triangle the triangle itself is an
admissible filling. In particular
\begin{equation}\label{linearinput}
 L_\Omega(\partial\widetilde\tau)=\Omega(\tau),\qquad
 |L_\Omega(c)|\le4m\,\varepsilon_\Omega\|c\|_1 .
\end{equation}
\subsection{Chains joining distant vertices}\label{graphs}
The linear functional $L_\Omega$ of \eqref{boundedL} assigns a number
to each finite cycle of graph edges in $X$. To compare three possibly
distant vertices, one might try joining the vertices by geodesics
and applying $L_\Omega$ to the resulting triangle. The perimeter in
\eqref{boundedL} could then be arbitrarily large.

The homological bicombing of Mineyev, Monod and Shalom
\cite[\S\S3--3.1]{MMS} gives the required substitute for geodesics.
\begin{lemma}\label{comb}
There is a common finite constant $C_0$ along the sequence and, for
each $X=X_j$, a $\Deck$-equivariant alternating choice of graph
one-chains $Q(x,y)$ for all pairs of vertices such that
\begin{equation}\label{chaininput}
 \partial Q(x,y)=y-x,\qquad
       \|Q(x,y)+Q(y,z)+Q(z,x)\|_1\le C_0
\end{equation}
for all triples, with no restriction on their distances.
\end{lemma}
\begin{proof}
We use the construction of Mineyev, Monod and Shalom
\cite[\S\S3--3.1, Proposition~10 and (1)--(2)]{MMS}. On a connected
hyperbolic graph of bounded valency it gives an automorphism-equivariant
alternating choice of finite edge chains with the indicated boundary
and a finite uniform bound on triangle sums. We use only chains between vertices. The
recursion for $q'$ uses the average of all geodesics between two
vertices and an equivariant averaging map on vertices. Both commute
with every graph automorphism. The alternating chain $q$ is half
the difference of $q'$ in the two orders, and the uniform triangle
bound is \cite[(2)]{MMS}.
Their convention uses both orientations as generators. Sending a
directed edge to its oriented simplicial chain commutes with boundary
and does not increase the norm.
It remains to ensure a common bound as the graph varies.
\paragraph{One bound for the whole sequence.}
To avoid any dependence on choices in the bicombing theorem, form
a single graph as follows. Number the remaining indices from one.
In each $X_j$ mark one orbit $O_j$ for its deck action and fix
$o_j\in O_j$. Use copies of the graphs $X_j$ as pieces. At every
marked vertex of a piece of type $j$ put one connecting edge to a
piece of type $j+1$, and also one to a piece of type $j-1$ if $j>1$.
Starting with $X_1$, fulfill each unused requirement with a fresh
copy of the indicated type, attached at its chosen vertex. Count
the incoming edge as already fulfilling the reverse requirement.
Continue inductively. The pieces are joined in a tree by single
edges. This gives a connected graph of bounded degree. It is
hyperbolic with a uniform slim-triangle constant \cite[Proposition~2.5]{Hull}, since every
connecting edge is a bridge and the portions of a geodesic triangle
inside a piece form a triangle or a bigon in that piece.

Each deck transformation of a chosen piece extends to an automorphism
of the whole graph. To see this, root the tree of pieces at that
piece. The transformation permutes its marked vertices and thus
the outgoing edges of each prescribed type. For each neighboring
pair of pieces to be matched, choose a deck isomorphism carrying the
incoming endpoint to the new incoming endpoint. This is possible
because all such endpoints in a piece belong to the marked orbit.
Repeat outward. Collapsing each branch off the chosen piece to its
attachment vertex defines a retraction which intertwines any such
extension with its restriction on the piece.

Apply \cite[\S3.1]{MMS} once to this connected graph. For endpoints
in a given piece, retract its chains onto that piece. An edge off the piece retracts to a vertex and represents
the zero one-chain. Retraction therefore commutes with boundary
and does not increase the $\ell^1$ norm.
The result is equivariant for the required deck action and has a
single bound for all triangle sums.

\end{proof}

\subsection{Cancellation on the original faces}\label{faces}
All chains are finite with real coefficients. We use one orientation
for each simplex, and the opposite orientation represents its negative.
We have proved \eqref{linearinput} and \eqref{chaininput} on the
cover with uniform constants.
\begin{proof}[Proof of Proposition~\ref{control} from
\eqref{linearinput} and \eqref{chaininput}]
After the replacement by the separated set, a labeling defines a simplicial map of the subdivided support into
$K_2$. For an original oriented edge $e$, lift the image of its
subdivided path to $X$, denote its chain by $c_e$, and let $x,y$ be
its lifted endpoints. Define a real number
\begin{equation}\label{edgecorrection}
                     b(e)=L_\Omega\big(c_e-Q(x,y)\big).
\end{equation}
Both chains have boundary $y-x$. Changing the initial lift translates
the entire path by one deck transformation. Equivariance of $Q$ and
invariance of $L_\Omega$ make $b(e)$ independent of this choice.
Reversing the lifted path shows $b(-e)=-b(e)$. These assertions hold
also when the path is closed downstairs and its lift is open.

Now lift the subdivided disk of one original oriented face $\tau$.
Such a lift exists because the disk is simply connected
\cite[Proposition~1.33]{Ha}. Equivalently, lift along edge paths
from one corner. The lift is independent of the path because each
small triangle lifts to a closed triangle. Write $x,y,z$ for the
three lifted corners in order. The interior edges of this disk
cancel. By \eqref{linearinput} and \eqref{edgecorrection},
\begin{equation}\label{straighten}
 \begin{aligned}
 \sum_{\tau'\subset\tau}\Omega(\tau')
    &=L_\Omega\Big(\sum_{e\subset\partial\tau}c_e\Big)\\
    &=L_\Omega\big(Q(x,y)+Q(y,z)+Q(z,x)\big)
                       +\sum_{e\subset\partial\tau}b(e),
 \end{aligned}
\end{equation}
where the edges have their boundary orientations and the paths
are lifted in this disk.

Multiply by $n_\tau$ and sum over the original faces. The last sum
is $b(\partial Z)=0$. In particular, an edge may occur in any number
of faces and with arbitrary integer multiplicities. No compatibility
between the lifts of different disks is required. Applying the two
bounds to the remaining terms gives
\[
 \left|\sum_{\tau'\ \mathrm{in}\ Z'}n_{\tau'}\Omega(\tau')\right|
             \le 4mC_0\varepsilon_\Omega |Z|_1 .
\]
This is \eqref{cyclebound}. Neither the length of a subdivided edge
nor the number of new faces enters the bound.
\end{proof}

The two cancellations have different roles. In \eqref{evaluation}
the short edge phases recover the actual period, including its
sign. In \eqref{straighten} the correction to a long subdivided
edge may be large. Its independence of the incident face is what
allows us to estimate the same period using just the original faces.

Combining the bound with Proposition~\ref{analytic} and
\eqref{evaluation} gives
\[
  1\le\left|\int_{Z_j}\iota_j^*A\right|
    \le 4m C_0\,\varepsilon_\Omega |Z_j|_1
    \le 4m C_0 N\,\varepsilon_\Omega\longrightarrow0 .
\]
This contradiction completes the proofs of Theorems~\ref{uniform}
and~\ref{thm:mod}, and hence of Theorem~\ref{main}.

\section{What remains for an odd indefinite form}\label{sec:last}

We return to the ordinary Yamabe invariant. Theorem~\ref{thm:mod}
constrains the Hodge splittings of any sequence approaching $S$.
No bound on the lattice coordinates of the classes is required.

\begin{corollary}\label{cor:sequence}
Suppose $Y(M,[g_j])\to S$ and $c_j$ are characteristic integral
classes with nonzero real images and $c_j^2=\tau(M)$. For the
harmonic representatives $\Phi_j$ one has
$\liminf_j\|\Phi_j^-\|_2>0$. The same assertion holds for $\Phi_j^+$.
\end{corollary}
\begin{proof}
If a subsequence satisfies $\|\Phi_j^-\|_2\to0$, then
$\|\Phi_j^+\|_2^2=\tau(M)+\|\Phi_j^-\|_2^2$ is bounded.
Fix a finite smooth triangulation and a finite list of integral
cycles spanning real two-dimensional homology, as in
the proof of Theorem~\ref{main}. One of them detects $c_j$ at
each index. Apply Theorem~\ref{thm:mod} with the maximum of their
sizes and use \eqref{holder}. Orientation reversal interchanges the
two parts and changes the signs of both $c_j^2$ and $\tau(M)$.
\end{proof}

The odd indefinite form of smallest rank is
$\langle1\rangle\oplus\langle-1\rangle$, for example on
$\cp^2\#\overline{\cp}^{\,2}$. There is a useful restriction on the
possible period lines of a sequence approaching $S$.
After signs of basis vectors are chosen, write the positive and
negative unit generators of the Hodge splitting as
\[
       p_t=(\cosh t,\sinh t),\qquad n_t=(\sinh t,\cosh t),
                 \qquad t\ge0 .
\]
Here the intersection products are $1,-1,0$ for $p_t^2,n_t^2$
and $p_t\cdot n_t$, respectively. Every characteristic vector has
odd coordinates. Among the positive-index classes the smallest
norm of the self-dual projection is precisely
\[
                       3\cosh t-\sinh t=e^t+2e^{-t}.
\]
Indeed for $(a,b)$ with $a^2>b^2$ we can assume $a>|b|\ge1$.
The projection length is at least
$\tfrac12((a-|b|)e^t+(a+|b|)e^{-t})$, where the two integer
coefficients are at least two and four. Equality is achieved by
$(3,1)$. Reversing orientation gives the identical minimum for
the other half. Thus \cite[Theorem 6]{GL} implies that any sequence
with $Y(M,[g_j])\to S$ must satisfy
\begin{equation}\label{ranktwo}
                       \liminf t_j\ge\log(1+\sqrt3).
\end{equation}
In fact $x+2/x<\sqrt{12}$ for $1\le x<1+\sqrt3$.

In the other direction the null characteristic vector $(1,1)$
has index zero and the norms of its two projections are both
$e^{-t}$. Corollary~\ref{cor:sequence} therefore gives
$\limsup t_j<\infty$. In particular escape of the period line to
the null cone cannot account for the spherical value.

These two exclusions leave a bounded range of polarizations to
analyze, if a maximizing sequence exists. For example at the
algebraic parameter $t=\log 4$, the minimum positive-index
projection has length $9/2>\sqrt{12}$. No nonzero index-zero
class can have an arbitrarily small negative projection at this
fixed splitting, since the null vectors with odd coordinates are
odd multiples of $(1,\pm1)$. Theorem~\ref{thm:mod} controls a
modified quotient. For $(1,1)$ at this parameter, passing back to
the ordinary quotient by \eqref{holder} costs $\pi\sqrt2$ in the
upper bound. The proof supplies no comparison of its gap with
that cost. This calculation concerns the estimates alone and
asserts no realization of a maximizing sequence. The argument
therefore leaves the general odd indefinite case unresolved.

\subsection{A restriction on concentration in the remaining range}

The freedom to vary the connection in Theorem~\ref{thm:mod} also
gives analytic information about the two harmonic directions.
This information does not follow just by bounding $t$.

\begin{proposition}\label{prop:tails}
Suppose the intersection form is $\langle1\rangle\oplus\langle-1\rangle$
and $Y(M,[g_j])\to S$. Denote by $\omega_j^\pm$ the harmonic
generators of the two Hodge lines, each of $L^2$ norm one. For
each fixed $\eta>0$ there exist, for all large $j$, smooth
unit-volume metrics $k_j\in[g_j]$ with
\[
 s_{k_j}>0,\qquad \|s_{k_j}-S\|_{4/3,k_j}<\eta,\qquad
 \lim_{D\to\infty}\limsup_{j\to\infty}
  \int_{\{|\omega_j^\pm|_{k_j}>D\}}|\omega_j^\pm|_{k_j}^2\dv_{k_j}=0 .
\]
The same metrics work for both signs. The tail bounds may depend on
$\eta$.
\end{proposition}

\begin{proof}
Start with a unit-volume Yamabe metric $g$ of constant scalar curvature
$y=Y(M,[g])\to S$, using \cite[Theorem 2.9]{Vi}. Write
$P=-6\Delta_g+y$ and $K=4\pi\sqrt2$. For the moment work with
$\omega=\omega^-$ and $d\mu=|\omega|_g^2\,dv_g$.
Choose the sign of $\omega$ so that the harmonic projection of the
class $(1,1)$ above onto this line is $r\omega$, where
$r=e^{-t}\le1$. The possible sign changes in the integral basis
give only finitely many determinant classes.

\paragraph{Testing a portion of the harmonic energy.}
Fix $0<a<1$. We claim that for all large $j$ and every measurable
$E$ with $\mu(E)\ge a$ there is a smooth $w>0$ with
\begin{equation}\label{capture}
     Pw>0,\qquad \|Pw\|_{4/3,g}\le2,\qquad
               \int_E|\omega|_g w^2\dg\ge c_a>0 .
\end{equation}
The constants and the lower threshold for $j$ are independent of $E$.

Put $B^-=(r/\mu(E))\one_E\omega$. Its harmonic projection is
$r\omega$, and $\|B^-\|_2\le a^{-1/2}$. It is an $L^2$ limit of
the negative parts of smooth curvature representatives $\Phi$ of the
chosen class. Indeed the annihilator, within anti-self-dual $L^2$
forms, of $\{(d\xi)^-:\xi\text{ a smooth one-form}\}$ consists of
weakly coclosed forms. They are closed by anti-self-duality and
smooth by elliptic regularity \cite[Theorem 16.1 and Remark 16.2]{Dy}.
Thus the annihilator is just $\R\omega$. Add exact forms to the
harmonic representative and vary the connection accordingly.

Since $c^2=0$, each such representative satisfies
$\|\Phi^+\|_2=\|\Phi^-\|_2$. We may therefore use
Theorem~\ref{thm:mod} with $B=2a^{-1/2}$ and a fixed finite list
of detecting cycles. The infimum in \eqref{modified} changes by
at most $K$ times the $L^2$ change of the negative part.
Passing to $B^-$ gives, for some $\delta_a>0$, a nonnegative
$v$ of unit $L^4$ norm with
\[
 E_g(v)-\frac{Kr}{\mu(E)}\int_E|\omega|_g v^2\dg\le S-\delta_a .
\]
For large $j$ it follows that
\[
     E_g(v)\le S+K/\sqrt a,\qquad
           \int_E|\omega|_g v^2\dg\ge a\delta_a/(2K).
\]

Solve $Pw_0=\one_E|\omega|_g v$ weakly. The right side has
$L^{4/3}$ norm at most one, and the positive energy form is
coercive. Testing with $v$ and using energy Cauchy--Schwarz gives
\[
 E_g(w_0)\ge\frac{(a\delta_a/(2K))^2}{S+K/\sqrt a}.
\]
On the other hand
$E_g(w_0)=\int_E|\omega|_g v w_0\,dv_g
\le(\int_E|\omega|_g w_0^2\,dv_g)^{1/2}$.
Approximate the right side of the equation by strictly positive
smooth functions in $L^{4/3}$. Solutions converge in energy and
$L^4$ by the Yamabe inequality, and are positive by the maximum
principle. This proves \eqref{capture}. The same proof after
reversing orientation applies to $\omega^+$.

\paragraph{A common conformal factor.}
For each $a=2^{-m}$, $m\ge1$, start with $E=M$. From \eqref{capture}
remove the part of $E$ where $w^2\ge(c_a/2)|\omega|_g$.
The removed set has $\mu$-measure bounded below by a positive
constant depending only on $a$. Indeed its integral in \eqref{capture}
is at least $c_a/2$, while $\|w\|_4\le 2/y$ by testing $Pw$ with $w$.
Apply Cauchy--Schwarz there. Repeat until the remaining set has
$\mu$-measure below $a$. Thus at most $N_m$ such functions suffice
for both signs together, with $N_m$ independent of $j$. Outside
the respective exceptional sets, some function in this list
satisfies $w^2\ge(c_a/2)|\omega|_g$.

Use these lists for $m\le m(j)$ where $m(j)\to\infty$ slowly enough
that all estimates hold. Fix numbers $\lambda_m>0$ with
$\sum N_m\lambda_m\le\epsilon$ and put
\[
 v_*=1+\sum_{m\le m(j)}\lambda_m\sum_i w_{m,i},\qquad
 u=v_*/\|v_*\|_4,\qquad k=u^2g .
\]
Then $Pu>0$, $\|v_*-1\|_4\le C\epsilon$ and
$\|Pv_*-y\|_{4/3}\le2\epsilon$. Since $\|v_*\|_4\ge1$,
\[
 \|s_k-S\|_{4/3,k}=\|Pu-Su^3\|_{4/3,g}
                     \le C\epsilon+|y-S| .
\]
Here $\|u^3-1\|_{4/3}\le3\|u-1\|_4$. Choose $\epsilon$ small
relative to $\eta$. For each fixed $m$ and all sufficiently large
$j$, outside a set of $\mu$-measure at most $2^{-m}$ we have
$|\omega|_k=u^{-2}|\omega|_g\le
2(1+C\epsilon)^2/(\lambda_m^2c_{2^{-m}})$.
Since $|\omega|_k^2\,dv_k=d\mu$, this proves the assertion.
\end{proof}

The estimate holds with a fixed scalar tolerance in $L^{4/3}$.
It gives neither the vanishing $L^2$ curvature term in
\eqref{holder} nor positivity of an unmodified chiral Bochner
formula. This is why it does not complete the argument for the
odd indefinite form.

\appendix
\section{A zero--one law for spin Green kernels}\label{binary}

Here the manifolds are spin and $D$ is the ordinary spin Dirac
operator. No line bundle or detecting cycle is required. We take
$\rho=0$ and $Y(M_j,[g_j])\to S$. Nonnegative scalar curvature
suffices in this appendix. In fact $s_g\ge0$ and $Y(M,[g])>0$
still give invertibility by the square formula, since a harmonic
spinor would be parallel and $s_g$ is positive somewhere. The
scalar estimates and the two-pole argument through
Proposition~\ref{prop:loss} only require nonnegativity in this case.

The half-spin representations in dimension four are quaternionic
lines. Explicitly, for $v\in\HH=\R^4$, one may use
$\Cl(v)=\left(\begin{smallmatrix}0&-\bar v\\v&0\end{smallmatrix}\right)$
acting on the left. Right quaternionic multiplication commutes
with the spin action and the connection
\cite[Definition~65.2 and Remark~65.3]{Wa}. Thus the two singular
values of $U_p^\pm$ coincide. Write $w_p^\pm$ for their common
\emph{squared} value. Then
\[
 \mathfrak w_p^\pm=(w_p^\pm)^2,\qquad
 w_p^+(q)=w_q^-(p),\qquad 0\le w_p^\pm\le1 .
\]
Both measures in \eqref{defmu} are positive, and the estimates in
Sections~\ref{sec:cap} and~\ref{sec:pairs} are symmetric in the signs.

\begin{theorem}\label{zeroone}
For any unit-volume representatives with $s_g\ge0$, any
$0<a<b$ and $0<\epsilon<1/2$, the product volume of
\[
 \{(r,q):a\le G_{rq}\le b,\quad\epsilon\le w_r^+(q)\le1-\epsilon\}
\]
tends to zero.
\end{theorem}

\begin{proof}
Suppose the product volume stays bounded away from zero along a subsequence.
By Fubini there is a fixed $d>0$ and a set of $q$ of volume at least
$d$ for which the indicated partners $r$ have volume at least $d$.
By reciprocity each such $q$ satisfies
\begin{equation}\label{badrow}
 \int_M G_{qz}\big(1-w_q^-(z)^2\big)\,dv_g(z)
                        \ge ad\big(1-(1-\epsilon)^2\big).
\end{equation}
A second application of Fubini fixes a pole $r$ with a subset
$Q_0$ of these $q$, of volume at least $d^2$, on which
$a\le U=G_r\le b$ and $w_r^+\ge\epsilon$.

We show that the lower bound alone on $Q_0$ produces a new pole
$p$ with $\mathfrak w_p^-$ close to one on a positive-volume
subset of $Q_0$. Use $h_r=U^2g$, $P=w_r^+$ and the pair
$(r^+,q^-)$ with $\beta=s$. As in Section~\ref{sec:cap} write
$H_{pq}=G_{pq}/(U(p)U(q))$ and define
\[
   B_0=\{a/2\le U\le2b,\ P\ge\epsilon/2\}.
\]
We claim that
\begin{equation}\label{spinK}
  \int_{B_0}\int(1-w_p^-(q))\dd K_s^p(q)\dv_g(p)
                     \le C_\epsilon(s^{-1}+\delta).
\end{equation}
Indeed apply the first inequality of \eqref{cs} to $(r^+,p^-)$.
Writing $e=\int P\,d\Lambda_s^p-P(p)\ge0$ gives
$\int(1-w_p^-)\,dK_s^p\le m^{-1}-P(p)/(P(p)+e)$.
By Jensen,
$2P(p)e\le\int P^2\,d\Lambda_s^p-P(p)^2$. Just as in the proof
of \eqref{kloss}, the integral of the last difference is bounded
by $C/s$ using \eqref{a}, \eqref{weak2} and $\mu_r^+(M)\le1$.
This proves the claim.

For $q\in Q_0$ restrict $p$ to $a/2\le U(p)\le2b$ and
$l_1s\le H_{qp}\le l_2s$. Outside a set of $q$ of volume $O_\epsilon(1/s)$
the discarded $\Lambda_s^q$-mass is at most $\epsilon/100$,
by \eqref{osc} for $\chi(U)$ and \eqref{push}, choosing the two
fixed endpoints sufficiently far apart. Let $B_q$ be the intersection of the retained set with $B_0$. In \eqref{flux} bound
the discarded part by Cauchy--Schwarz, and on the further
exclusion $P(p)<\epsilon/2$ use the bound on the length at $p$.
This gives
\[
 \sqrt\epsilon\le\sqrt{\epsilon/(100m)}
                +\sqrt{\epsilon/(2m)}+\sqrt{K_s^q(B_q)} .
\]
Hence $K_s^q(B_q)\ge c_\epsilon>0$ for large $j$. The density on
this band is at most $Cs^2$ relative to $dv_g(p)$, so these pairs
have product volume at least $c/s^2$. In the reverse order the
density of $K_s^p(q)$ is at least $c's^2$ relative to $dv_g(q)$.
By \eqref{spinK}, imposing $\mathfrak w_p^-(q)\ge99/100$ discards
at most $C_\epsilon s^{-2}(s^{-1}+\delta)$ in product volume.
Fix $s$ sufficiently large, then take $j$ large. Fubini gives a
single $p$ and a subset of $Q_0$ of uniformly positive volume where
this last condition holds and $G_p$ stays in a fixed compact
subinterval of $(0,\infty)$. Proposition~\ref{prop:loss} with
this pole contradicts \eqref{badrow}.
\end{proof}

\begin{corollary}
If also $\|s_g-S\|_2\to0$ and $\liminf I(g)>0$, then $I(g)\to1$.
\end{corollary}
\begin{proof}
By \eqref{large} and \eqref{weak} a positive amount of the integral
of $\mathfrak w_r^+(q)$ lies on a fixed band $a\le G_{rq}\le b$.
Along any subsequence, the theorem and Fubini therefore supply a
pole $r$ and a set $D$ of volume bounded below on this band with
$\mathfrak w_r^-(q)\ge99/100$, interchanging the variables.
Proposition~\ref{prop:loss} applies. Intersect $D$ with the set
in \eqref{large} for a sufficiently small fixed $d$. Dividing
by the Green lower bound gives \eqref{seed} for this intersection
in $g$. The argument following \eqref{seed} gives $I(g)\to1$.
\end{proof}

\section{Scalar compactness beyond near-minimizers}\label{compact}

The coordinate functions of Section~\ref{profiles} have a further
property. For any sequence bounded in $H^1$, they suffice to approximate
a subsequence in $L^2$ by pullbacks of smooth functions on the
round sphere, to any prescribed accuracy. The proof averages
the variance inequality over a family of round conformal factors.

\begin{proposition}\label{compactprop}
For a framed sequence as in Proposition~\ref{profile}, let $f_j$
be real and bounded in $H^1(h_j)$. After extraction there is
$f\in H^1(\Sp)$ such that for every smooth $F$ on $\Sp$,
\[
       \lim_j\|f_j-F\circ x_j\|_{2,h_j}^2=\|f-F\|_{2,*}^2,
       \qquad E_*(f)\le\liminf_j \ebar_{h_j}(f_j).
\]
\end{proposition}

\begin{proof}
Pass to a subsequence realizing the lower limit of $\ebar_{h_j}(f_j)$.
Write $F^\sharp=F\circ x_j$. First assume $|f_j|\le C$.
After passing to a subsequence, $\|f_j\|_2^2\to c$ and
$(x_j)_*(f_j\,dv_h)$ converges weakly to $f\,d\sigma$ with
$|f|\le C$ by the convergence of the volume distributions.
Cauchy--Schwarz gives $\|f\|_{2,*}^2\le c$. Equality is exactly
what is missing for the asserted distance formula.

Fix $0<r<1$, $z\in\Sp$, and set
\[
 B_z(x)=\lambda_{-rz}(x)=\frac{1-r^2}{1+r^2-2r\,x\cdot z},
                   \qquad u=B_z^\sharp .
\]
For this fixed $r$, $\ebar_h(u)=S+o(1)$ and $\|u\|_4=1+o(1)$
uniformly in $z$. Write $m_k=\int u^4 f_j^k\dvh$ for $k=1,2$.
Apply \eqref{variance} with the normalized $u$ and $F=f_j$.
The normalization factors can be removed with uniform $o(1)$ error
because $u$ is bounded for fixed $r$ and the Dirichlet energies
are bounded. Thus
\[
       S(m_2-m_1^2)\le 3\int u^2|df_j|^2\dvh+o(1).
\]
Integrate over $z$ in round probability measure. The kernel
$B_z(x)^4$ is symmetric with integral one in either variable, so
the integrated second moment tends to $c$. The integrated square
of the first moment tends by bounded convergence to $\|P_r f\|_2^2$,
where $P_r f(z)=\int B_z(x)^4 f(x)\,d\sigma(x)$. Jensen's inequality
gives $\|P_r f\|_2^2\le\|f\|_2^2$. Hence
\[
  S(c-\|f\|_2^2)\le
   3\big(\sup_j\|df_j\|_2^2\big)\int_\Sp B_z(x)^2\dd\sigma(z).
\]
The integral on the right is independent of $x$ and tends to zero
as $r\uparrow1$. Outside a small cap about $x$ the integrand tends
uniformly to zero, and on the cap its integral is at most the square
root of the cap volume. This proves equality and the distance formula.

For general $f_j$, \eqref{sob} bounds their $L^4$ norms. Truncation
to $[-K,K]$ therefore costs at most $C/K$ in $L^2$. Use one diagonal
subsequence for integer $K$. The limiting functions $f^{(K)}$
are Cauchy in $L^2(\Sp)$, since the two distance formulas and the
triangle inequality give
\[
 \|f^{(K)}-F\|_2\le C/K+C/L+\|f^{(L)}-F\|_2
\]
and one can approximate $f^{(L)}$ by smooth $F$. Letting $K\to\infty$
gives the same distance formula for $f_j$ and the limit $f$. By
polarization we have convergence of the pairings with $F^\sharp$.

For the energy, the one-form
$\omega=\alpha\sum_a(\partial_aF)(x_j)\theta_a$ from
Section~\ref{profiles}, using any smooth ambient extension of $F$,
satisfies
\[
 \|\omega-dF^\sharp\|_2+
                \|d^*\omega+(\lap_*F)^\sharp\|_2=o(1).
\]
Indeed the divergence calculation there has $L^2$ error since
$\theta$ is bounded and all errors in \eqref{gramX}--\eqref{derX}
and $dx_j-\alpha\theta$ are small in $L^2$.
Integrate by parts against $f_j$ and expand
$\|df_j-dF^\sharp\|_2^2\ge0$. It follows that
\[
 \liminf_j\int |df_j|^2\dvh\ge
         2\int_\Sp f(-\lap_*F)\dd\sigma-\int_\Sp|dF|_*^2\dd\sigma .
\]
Taking finite spectral projections of $f$ for $F$ bounds the sum
of squares of its coefficients weighted by the eigenvalues of
$-\lap_*$ \cite[Theorem~17.1]{Dy}. The projections are thus Cauchy
in $H^1$ and their limit is $f$. The scalar term converges by the
distance formula and $\|\sbar_h-S\|_2\|f_j\|_4^2=o(1)$.
\end{proof}

\begin{remark}
For Proposition~\ref{profile} and this appendix one may start with
four $L^2$-orthonormal complex columns in $H^1$ satisfying just
the Killing error in \eqref{frame}, together with
$\|\sbar_h-S\|_2=o(1)$ and $\ybar\to S$. Smooth approximation
followed by constant orthonormalization is available at each index.
For each fixed unit combination $\psi$, the metric connection
$\nabla-\kappa\Cl$ gives $\|d|\psi|\|_2=o(1)$, so \eqref{sob}
implies $\||\psi|^2-1\|_2=o(1)$. Polarization recovers the Gram
estimate. A smooth radial truncation unchanged up to length $3/2$
and bounded by two changes each column by $o(1)$ in $L^4$.
It preserves the small error since it has bounded differential and
commutes with metric parallel transport. A fixed bound of two is
sufficient for all the coordinate arguments. Even the sign assumption
on $\sbar_h$ can be dropped here. Replace it by $S$ in the quadratic
form, changing energies by $o(1)\|v\|_4^2$ and retaining a lower
bound $(S-o(1))\|v\|_4^2$. This permits the splitting in
Lemma~\ref{tails}.
\end{remark}

\Needspace{10\baselineskip}
\section*{Use of AI}
\addcontentsline{toc}{section}{Use of artificial intelligence}
The core mathematical
arguments in this paper are due to ChatGPT Astra 6.2 Pro. It proposed proof strategies, drafted and
simplified proofs. It also assisted
with literature searches, checked references and calculations, and
reviewed the manuscript for gaps and inconsistencies. Responsibility
for the mathematical claims and the references rests with the authors.

\clearpage
\phantomsection
\Needspace{9\baselineskip}
\bigskip
\noindent\rule{\linewidth}{0.4pt}\par\medskip
\noindent
\begin{minipage}[t]{0.49\linewidth}
\raggedright\small
\textbf{Kazuo Akutagawa}\\[3pt]
Department of Mathematics\\
Chuo University\\
1-13-27 Kasuga, Bunkyo-ku\\
Tokyo 112-8551, Japan\\[3pt]
\href{mailto:akutagawa@math.chuo-u.ac.jp}{\texttt{akutagawa@math.chuo-u.ac.jp}}
\end{minipage}\hfill
\begin{minipage}[t]{0.46\linewidth}
\raggedright\small
\textbf{Harish Seshadri}\\[3pt]
Department of Mathematics\\
Indian Institute of Science\\
Bangalore 560012, India\\[3pt]
\href{mailto:harish@iisc.ac.in}{\texttt{harish@iisc.ac.in}}
\end{minipage}
\end{document}